\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Bodies of dust that touch: non-unique futures for an open set among data that consist of separate bodies},pdfauthor={Sebastian Drazsky}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\intr}{\operatorname{int}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\ang}{\operatorname{ang}}

\newcommand{\sg}{\sqrt{|g|}}
\newcommand{\sgo}{\sqrt{|g_0|}}
\newcommand{\Bc}{\mathcal{B}}
\newcommand{\Cc}{\mathcal{C}}
\newcommand{\Dc}{\mathcal{D}}
\newcommand{\Ec}{\mathcal{E}}
\newcommand{\Kc}{\mathcal{K}}
\newcommand{\Nc}{\mathcal{N}}
\newcommand{\Oc}{\mathcal{O}}
\newcommand{\Sc}{\mathcal{S}}
\newcommand{\Tc}{\mathcal{T}}
\newcommand{\Uc}{\mathcal{U}}
\newcommand{\Vc}{\mathcal{V}}
\newcommand{\Xc}{\mathcal{X}}
\newcommand{\Mh}{\hat M}
\newcommand{\bb}{\mathfrak{b}}
\newcommand{\nn}{\mathsf{n}}
\newcommand{\vv}{\mathsf{v}}
\newcommand{\Hg}{\mathsf{H}}
\newcommand{\Qg}{\mathsf{Q}}
\newcommand{\Nn}{\mathfrak{N}}
\newcommand{\step}[1]{\par\addvspace{4pt plus 1.5pt}\noindent\emph{#1}\ }
\newcommand{\responsibility}[1]{#1}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[enumerate,2]{label=\textup{(\alph*)},leftmargin=1.9em,itemsep=2pt,topsep=2pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\begin{document}
\abovedisplayshortskip=4pt plus 2pt
\setbox0\hbox{\normalfont\tiny$a_{a_a}$\scriptsize$a_{a_a}$\footnotesize$a_{a_a}$\small$a_{a_a}$}

\title[Bodies of dust that touch]{Bodies of dust that touch:\\ non-unique futures for an open set\\ among data that consist of separate bodies}
\author{Sebastian Drazsky}
\address{Independent researcher}
\urladdr{https://sebastiandrazsky.com}
\date{1 January 2027}

\begin{abstract}
Among data that consist of separate bodies we find a non-empty open set of smooth initial data for Einstein's equations with dust, without symmetry, that do not determine the future. The solution is smooth until two of the bodies touch, and there the classical solution ends. The data have a continuum of maximal globally hyperbolic futures that contain this smooth part, no two of them isometric relative to the data. The metrics are $C^{1,1}$, there are no surface layers, and energy, momentum and rest mass are exactly conserved. No region that contains its own past and reaches into the causal future of the contact is common to all maximal futures. Nor do the data determine the future on average: a continuum of different smooth averaged metrics are $C^1$ limits of exact solutions, each of which has one velocity at each point. Open means open among data with separate bodies, in a topology of finitely many derivatives on compact sets. Nothing is proved about thin matter in the gap between the bodies, and near every example there are such data. The proof contains a local existence theorem for several dusts that exchange matter, and it uses the main theorem of a separate preprint.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
How far do initial data determine the future? As long as the solution is smooth, Einstein's equations answer this completely: smooth data have a unique maximal smooth development \cite{FouresBruhat1958,ChoquetBruhatGeroch1969}. In the presence of matter the smooth solution often ends after a finite time, and it can be continued only in a weaker sense. We study the simplest way in which this happens. Two separate bodies of dust move towards each other through vacuum, and they touch.

Dust has a density $\rho\ge0$ and a velocity $u$ with $g(u,u)=-1$, and no pressure. In units with $G=c=1$ its equations are
\begin{equation}\label{eq:dust}
G^{ab}[g]=8\pi\rho\,u^au^b,\qquad\nabla_a(\rho u^a)=0 .
\end{equation}
The first one contains the conservation of energy and momentum, the second one is the conservation of rest mass. When two bodies touch, two velocities meet at one point. What happens then is not contained in \eqref{eq:dust}, if one looks for a classical solution: there is none. If one accepts metrics whose first derivatives are Lipschitz continuous, so that the curvature is a bounded function and \eqref{eq:dust} holds almost everywhere, there are solutions, and there are too many of them.

The contact of two bodies has an advantage over other singularities of matter: its stability has a simple reason, which needs no symmetry. If two bodies touch with a normal relative velocity, so do all pairs of bodies that are close to them. No theorem on the formation of a singularity is needed. The price is that the statement is about a class of data, those that consist of separate bodies.

\subsection{Results}
A \emph{datum with $N$ separate bodies} is a smooth solution of the constraints on a $3$-manifold $\Sigma$ whose matter consists of $N$ compact disjoint bodies of dust with smooth surfaces, smooth velocities and smooth densities that are positive exactly inside the bodies. The set $\Dc_N$ of these data carries the topology of closeness of finitely many derivatives on compact sets; no condition is imposed outside a compact set that contains the bodies. A \emph{future} of a datum is a globally hyperbolic spacetime with Cauchy surface $\Sigma$, the given past side of $\Sigma$, a $C^{1,1}$ metric, locally bounded density and one measurable velocity, in which the first equation \eqref{eq:dust} holds almost everywhere and no rest mass is destroyed, $\nabla_a(\rho u^a)\ge0$. It is \emph{maximal} if it has no proper extension of this kind. A part of a future \emph{contains its own past} if it contains all points after $\Sigma$ that are in its causal past. A first contact of two bodies is \emph{regular} if their surfaces meet transversally, along a spacelike surface, with a normal relative velocity. The exact definitions are in Section~\ref{sec:setting}.

\begin{mainthm}[futures of bodies that touch]\label{thm:A}
Among data that consist of separate bodies the following holds. Let $N\ge2$.
\begin{enumerate}
\item\label{A:open} The set $\Uc_N$ of all data that have a regular first contact is open in the set $\Dc_N$ of all data with $N$ separate bodies.
\item\label{A:sym} For $\Sigma=\RR^3$ the set $\Uc_N$ has a non-empty subset $\Uc_N'$, open in $\Dc_N$, that consists of data without symmetry: no isometry of $\Sigma$ except the identity preserves the datum; no connected globally hyperbolic development (in the sense of Section~\textup{\ref{sec:symmetry}}) whose metric is smooth near $\Sigma$ has a non-zero Killing field; and no isometry of such a development, except the identity, maps $\Sigma$ to itself. Some of the data in $\Uc'_N$ are complete and asymptotically flat.
\item\label{A:futures} Every datum in $\Uc_N$ has a continuum of maximal futures. More precisely, let $p$ be a regular first contact. There are a manifold $\Mh$, a closed acausal smooth spacelike surface $\Cc\ni p$ of dimension two in $\Mh$, and futures of the datum on $\Mh$ with the following properties.
\begin{enumerate}[ref=\textup{(iii)(\alph*)}]
\item\label{A:before} \emph{Before the contact.} $M_0=\Mh\setminus J^+(\Cc)$ is the same set for all of them. On $M_0$ they are equal to one and the same $C^\infty$ solution with dust, and $J^-(p)\setminus\{p\}\subset M_0$.
\item\label{A:ends} \emph{At the contact the classical solution ends.} There is a spacelike hypersurface $\{t=0\}$ through $p$ with the following property. No metric of class $C^{1,1}$ near $p$ that is equal to the smooth solution for $t<0$ satisfies $G^{ab}=8\pi\rho u^au^b$ with a continuous tensor $\rho u^au^b$ and $\nabla_a(\rho u^a)\ge0$. In particular no $C^2$ metric does.
\item\label{A:after} \emph{After the contact.} On $\Mh$ the metrics are $C^{1,1}$, the density is $C^\infty$, and \eqref{eq:dust} holds almost everywhere and in the sense of distributions. Outside the closure of a region $\Omega\subset J^+(\Cc)$ everything is $C^\infty$; in $\Omega$, outside a locally finite family of small spheres, $g\in C^2$ and $u$ is continuous. There is a continuum of maximal futures that contain such solutions, and with them $M_0$, and no two of these maximal futures are related by an isometry that is the identity on the past side of $\Sigma$.
\item\label{A:common} \emph{Nothing after the contact is common to all.} Let $M$ be a maximal future that contains one of these solutions. No open part $W$ of $M$ that contains its own past and meets $J^+(\Cc)$ embeds in all maximal futures of the datum.
\end{enumerate}
\end{enumerate}
The statements on maximal futures in \ref{A:after} and \ref{A:common} also hold if maximal is understood in the smaller class with $\nabla_a(\rho u^a)=0$, or in the larger class of averaged solutions of Definition~\textup{\ref{def:sol}}. In the smaller class rest mass is conserved everywhere in the maximal futures.
\end{mainthm}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figure/bodies.pdf}
\caption{Two bodies that touch, for the free motion in flat space from which the examples in Section~\ref{sec:examples} are obtained: one ball is at rest, the other one has the velocity $\frac12$. Left: three moments. Right: the plane through the line of the centres, time upwards. White and the two bodies: the part $M_0$, which the maximal futures of Theorem~\ref{thm:A}\ref{A:after} have in common. Shaded: the causal future of $\Cc$. No region that contains its own past and reaches into the shaded part is common to all maximal futures. Dark: the region $\Omega$ behind the contact in which both bodies are present, where the velocity of the exact solutions is rough. The small circles stand for the balls that accumulate at $\Cc$; in each of them there is a choice between two solutions.}\label{fig:bodies}
\end{figure}

One can ask whether the data determine at least an averaged future, and leave open only the fine motion. They do not.

\begin{mainthm}[the averaged future is not determined]\label{thm:B}
Among data that consist of separate bodies, let a datum in $\Uc_N$ be given. There are an uncountable set $\Lambda\subset(0,1]$ and for every $\lambda\in\Lambda$ a $C^\infty$ metric $g_\lambda$ and a $C^\infty$ current $J_\lambda$ on $\Mh$, equal to the smooth solution before the contact, such that:
\begin{enumerate}
\item\label{B:av} $(g_\lambda,J_\lambda)$ is an averaged solution with dust, the matter of several streams, and $\nabla_aJ_\lambda^a=0$.
\item\label{B:lim} It is a limit of exact solutions with one velocity: there are futures $(g_{\lambda,i},\rho_\lambda,u_{\lambda,i})$, $i\in\NN$, as in Theorem~\textup{\ref{thm:A}\ref{A:futures}} with $g_{\lambda,i}\to g_\lambda$ in $C^1$, bounded second derivatives, and $\rho_\lambda u_{\lambda,i}\to J_\lambda$ weakly.
\item\label{B:diff} For $\lambda\ne\lambda'$ no isometry from $g_\lambda$ to $g_{\lambda'}$ is the identity on the past side of $\Sigma$. There is a number $i_0=i_0(\lambda,\lambda')$ such that the same is true for $g_{\lambda,i}$ and $g_{\lambda',i'}$ whenever $i,i'\ge i_0$, and for all maximal futures that contain them.
\end{enumerate}
The set $\Lambda$ has $0$ as an accumulation point, and for $\lambda\to0$ these averaged solutions tend to the free passage of the two bodies through each other. So free passage is a limit of exact solutions with one velocity, too.
\end{mainthm}

The third result is a tool, but it may be of use elsewhere: Einstein's equations with several dusts that may exchange matter, with conservation of energy and momentum, are locally well posed in $C^\infty$ without symmetry. Without exchange the solutions are stable also for separate bodies (Theorem~\ref{thm:W}). The solution before the contact and the averages after it are obtained from this theorem.

\subsection{What should be known at once}\label{sec:caveats}
\begin{itemize}
\item \emph{Open means: open among data that consist of separate bodies.} An open set among all smooth data with dust is not obtained. Nothing is proved about thin matter in the gap between the bodies, and near every example of Section~\ref{sec:examples} there are such data: each of these examples is a limit, with all derivatives on compact sets, of data in which the density is positive in a ball that contains all the bodies (Remark~\ref{rem:gap}).
\item \emph{The topology} is that of finitely many derivatives on compact sets. It sees the bodies, their velocities and the field near them; the behaviour at infinity is left free.
\item \emph{Symmetry.} An isometry of a development that moves $\Sigma$ to another surface is not excluded, unless it moves a certain point of $\Sigma$ only a little (Section~\ref{sec:symmetry}).
\item \emph{One velocity at each point is an idealisation after the contact.} The obvious alternative is that the bodies pass freely through each other. Then there are two velocities at one point. This is a solution of the Einstein--Vlasov system \cite{Andreasson2011}, with a measure as distribution function, and not of \eqref{eq:dust}. It belongs to a different matter model, and in this model the future may well be determined. Our theorems say that the equations for dust with one velocity, with all their conservation laws, do not determine the future of smooth data. They say nothing about the collision of bodies with pressure.
\item \emph{After the contact the solutions are rough in the velocity.} In $\Omega$ the velocity $u$ comes from convex integration. It is continuous outside some small spheres, and it fluctuates on arbitrarily small scales. We do not claim that a natural process produces such a motion, or that the futures are equally natural.
\item \emph{That averaged solutions alone are not unique is elementary.} The definition allows several streams that scatter into each other at any rate. The content of Theorem~\ref{thm:B} is that each of the averaged futures there is a limit of exact solutions of \eqref{eq:dust}.
\item \emph{Not every maximal future is described.} Theorem~\ref{thm:A} gives a continuum of maximal futures with the same smooth part $M_0$. We do not prove that every maximal future of these data contains $M_0$ (Section~\ref{sec:questions}).
\item \emph{No size is claimed.} Smooth densities vanish to infinite order at the contact, so near $\Cc$ all these futures are extremely close to each other. How large the differences become later is not studied here.
\item \emph{The proofs were developed with an AI system, and no human expert has checked them.} Moreover Theorem~\ref{thm:A}\ref{A:futures} and Theorem~\ref{thm:B} depend on the main theorem of \cite{Paper1}, a preprint that has not been refereed. Parts \ref{A:open} and \ref{A:sym} of Theorem~\ref{thm:A}, the statement \ref{A:ends} there and Theorem~\ref{thm:W} do not depend on it (Section~\ref{sec:ai}).
\end{itemize}

\subsection{Idea of the proof}\label{sec:idea}
A smooth metric with a smooth conserved current $J$ is an average of exact solutions of \eqref{eq:dust} if, with $n=-\tr T$, the tensor $T-\frac1nJJ$ is positive definite and $J$ is longer than $n$ \cite{Paper1}. For two dusts that pass freely through each other, $T=\rho_1u_1u_1+\rho_2u_2u_2$ and $J=\rho_1u_1+\rho_2u_2$, so
\begin{equation}\label{eq:rankone}
T-\tfrac1n\,JJ=\frac{\rho_1\rho_2}{\rho_1+\rho_2}\,(u_1-u_2)(u_1-u_2).
\end{equation}
This has rank one, which is not enough. So we let a part of the two streams scatter into several further streams. Each pair of particles leaves the two bodies and reappears in new streams whose mean velocity is $\frac12(u_1+u_2)$; then mass, energy and momentum are conserved. The new streams have to stay in the region $\Omega$ where both bodies are present, that is, they have to run away from both surfaces. That there are enough velocities of this kind is a small fact about convex hulls in a tangent space (Lemma~\ref{lem:hull}). With them $T-\frac1nJJ$ is positive definite in $\Omega$, and only ratios of densities enter in the estimates. So they hold up to the boundary of $\Omega$, however the densities vanish there, and the exact solutions fit to the undisturbed bodies without a layer.

The rate $\lambda$ of the scattering is free. This gives Theorem~\ref{thm:B}. In every small ball in $\Omega$ there are at least two exact solutions that are not related by any isometry of the ball that is the identity on its boundary to first order (Lemma~\ref{lem:ball}). Balls that accumulate at $\Cc$ give a continuum, and causality theory and Zorn's lemma carry this over to maximal futures. No uniqueness theorem for weak solutions is used. Openness follows from the stability of solutions with several dusts.

\subsection{Relation to earlier work, and what is new}\label{sec:earlier}
\emph{Bodies of dust.} Choquet-Bruhat and Friedrich \cite{ChoquetBruhatFriedrich2006} proved existence and uniqueness for Einstein's equations with dust, without symmetry and with densities that may vanish on open sets; bodies of a fluid with pressure were treated by Rendall \cite{Rendall1992}. This covers the motion of our bodies until they touch. For several dusts at the same place that exchange matter we found no reference, and a proof is given in Section~\ref{sec:dusts}.

\emph{Dust after a crossing.} In spherical symmetry layers of dust cross each other, and the continuation beyond the crossing has a long history; see \cite{PapapetrouHamoui1967,ClarkeODonnell1992,FrauendienerKlein1995} and the references in \cite{Smith2026}. Frauendiener and Klein \cite{FrauendienerKlein1995} stated for infinitely thin shells that Einstein's equations do not fix what happens. Nolan \cite{Nolan2003} constructed weak solutions beyond a crossing. The equation for the mass can be written as a conservation law in several ways, and these lead to different solutions; he pointed out that this happens for open sets of data. His metric is bounded but not continuous, and the setting is spherically symmetric. Fazzini and Mehmood \cite{FazziniMehmood2025} discuss this non-uniqueness further. One of these solutions has a continuous metric, but they find that its shock can move faster than light, and they argue for a thin shell that satisfies the junction conditions instead. In the present paper the equations are fixed, the metric is $C^{1,1}$, so that energy and momentum are conserved without any further choice, and there is no symmetry. The rule that dust which meets forms a thin shell restores uniqueness for spherical dust that falls inwards \cite{Smith2026}; such solutions have surface layers and are not in our class.

\emph{Convex integration.} The method goes back to Nash \cite{Nash1954} and Kuiper \cite{Kuiper1955a}. De Lellis and Sz\'ekelyhidi \cite{DeLellisSzekelyhidi2009,DeLellisSzekelyhidi2010} brought it to fluids and showed that bounded solutions of the Euler equations are not unique, even with entropy conditions. Chiodaroli, Kreml, M\'acha and Schwarzacher \cite{ChiodaroliEtAl2021} found $C^\infty$ data for the isentropic Euler equations in two dimensions with infinitely many bounded admissible solutions that agree until a plane compression wave breaks. Chen, Vasseur and Yu \cite{ChenVasseurYu2021} found for these equations, in two and three dimensions and for a range of pressure laws, a set of data that is dense in the space of data of finite energy and in which every datum has infinitely many global solutions that satisfy the energy inequality in its integral form; they do not claim that these data are smooth. There is no gravity in these papers, and open sets of data are not considered. For Einstein's equations with a fluid the method was developed by the author in \cite{Paper1}. It was applied in \cite{Paper2} to shock waves in a radiation fluid, with a continuum of developments for spherically symmetric data that are open among spherically symmetric data fixed outside a shell. In \cite{Companion} this is extended to ordinary gases, and it is shown that without symmetry such data are dense: for radiation and for these gases all smooth data with positive density can be changed in a small ball, by as little as one likes in $W^{2,q}\times W^{1,q}$ for every $q<\infty$, such that they have a continuum of developments. No open set without symmetry is obtained there. In \cite{Paper3} the method was applied to shells of dust: spherically symmetric data, for which no open set is claimed, have futures with and without a black hole. The present paper takes the passage from averages to exact solutions from \cite{Paper1} and uses nothing from \cite{Paper2}, \cite{Companion} and \cite{Paper3}. It says less than \cite{Paper3} about how different the futures are. It differs from \cite{Companion} in the matter, which is dust without pressure, in the singularity, which is a contact and not a shock, and in the set of data, which is open in a class that is defined without symmetry.

To our knowledge the following is new.
\begin{enumerate}
\item There are $C^\infty$ data without symmetry for Einstein's equations with dust that have more than one maximal future in a class of $C^{1,1}$ metrics, without surface layers and with exact conservation of energy, momentum and rest mass. For fluids with pressure such data are found in \cite{Companion}.
\item Such data form a non-empty open set among data that consist of separate bodies, with no symmetry assumed in the definition of the class.
\item No part of a future that contains its own past and reaches into the causal future of the contact is common to all maximal futures. For shocks a statement of this kind is proved in \cite{Companion}.
\item The data do not determine an averaged future either, even if only averages of exact solutions with one velocity are admitted.
\item Einstein's equations with several dusts that exchange matter, with conservation of energy and momentum, are locally well posed without symmetry.
\end{enumerate}
We searched the literature until 1 January 2027. Apart from the texts of the author named above we found nothing of this kind. This is a statement about our search.

\emph{Order of the paper.} Section~\ref{sec:setting} contains the definitions and the tools. Section~\ref{sec:contact} describes the geometry of the contact, Section~\ref{sec:average} the averaged solutions. In Section~\ref{sec:ends} we show that the classical solution ends at the contact. Section~\ref{sec:futures} proves Theorem~\ref{thm:A}\ref{A:futures} and Section~\ref{sec:averaged} Theorem~\ref{thm:B}. Section~\ref{sec:open} treats open sets, examples and symmetry and proves Theorem~\ref{thm:A}\ref{A:open} and~\ref{A:sym}. The existence theorem for several dusts is proved in Section~\ref{sec:dusts}. Section~\ref{sec:questions} lists questions that are open here, and Section~\ref{sec:ai} says how the text was made and checked.

\section{Definitions and tools}\label{sec:setting}

\subsection{Conventions}
The signature is $(-,+,+,+)$ and $G=c=1$. For a metric $g$ let $T^{ab}[g]=G^{ab}[g]/8\pi$ and $\tr T=g_{ab}T^{ab}$. For a vector $v$ and a function $s$ we write $v(s)=v^a\partial_as$. For a timelike vector $J$ let $|J|=(-g(J,J))^{1/2}$. A symmetric tensor $A^{ab}$ is a quadratic form on covectors, and $A\ge0$ and $A>0$ refer to this form. Smooth means $C^\infty$. Manifolds are Hausdorff and have a countable base. A metric is $C^{1,1}$ if its first derivatives are locally Lipschitz continuous. Then its second derivatives are locally bounded functions, and they are also its distributional derivatives. Changes of charts are at least of class $C^{2,1}$; such a manifold has a $C^\infty$ atlas inside its $C^{2,1}$ structure. An \emph{isometric map} is a $C^2$ map between manifolds of equal dimension that preserves the metrics, and an \emph{isometry} is a bijective one.

\begin{definition}\label{def:sol}
Let $M$ be a time-oriented manifold with a $C^{1,1}$ metric $g$.
\begin{itemize}[leftmargin=2.7em]
\item[(W)] A \emph{weak solution} consists of $g$, a measurable $\rho\ge0$ and, where $\rho>0$, a measurable future unit timelike $u$, such that $G^{ab}[g]=8\pi\rho u^au^b$ almost everywhere and $\nabla_a(\rho u^a)\ge0$ as a distribution.
\item[(R)] It \emph{conserves rest mass} if $\nabla_a(\rho u^a)=0$.
\item[(A)] An \emph{averaged solution} consists of $g$ and a measurable vector field $J$ such that, with $n:=-\tr T[g]$,
\begin{equation}\label{eq:averaged}
n\ge0,\quad T[g]\ge0,\quad n\,T[g]-JJ\ge0\ \ \text{almost everywhere,}\quad\nabla_aJ^a\ge0\ \ \text{as a distribution.}
\end{equation}
\end{itemize}
\end{definition}

A weak solution is an averaged one with $J=\rho u$ and $n=\rho$. We use the letter $J$ for $\rho u$ in all three classes. $T$ is locally bounded, and $J(\xi)^2\le n\,T(\xi,\xi)$ for covectors $\xi$, so $J$ is locally bounded. $\nabla_aT^{ab}=0$ as a distribution: mollified metrics converge in $C^1$, their second derivatives are bounded and converge almost everywhere, and the Bianchi identity passes to the limit. Finally, \emph{to be a solution in one of the three classes is a local property, and it is preserved by isometries that carry $J$ to $J$ and preserve the direction of time.}

Averaged solutions contain every mixture of streams. For $T=\sum_a\mu_a\vv_a\vv_a$ and $J=\sum_a\mu_a\vv_a$ with $\mu_a\ge0$ and future unit vectors $\vv_a$ we have $n=\sum_a\mu_a$ and
\begin{equation}\label{eq:mixture}
n\,T-JJ=\tfrac12\sum_{a,b}\mu_a\mu_b\,(\vv_a-\vv_b)(\vv_a-\vv_b)\ \ge0 .
\end{equation}
The definition allows several streams that exchange matter at any rate. So nobody will expect that averaged solutions are unique.

\subsection{Data, several streams, first contact}\label{sec:data}
Let $\Sigma$ be a connected $3$-manifold. A \emph{datum with $N$ separate bodies} is a collection $D=(h,k;(s_a,\rho_a,v_a)_{a\le N})$ of smooth fields on $\Sigma$: a Riemannian metric $h$; a symmetric tensor $k$; functions $s_a$ with $ds_a\ne0$ on $\{s_a=0\}$ for which the \emph{bodies} $B_a=\{s_a\ge0\}$ are non-empty, compact and pairwise disjoint; densities $\rho_a\ge0$ with $\{\rho_a>0\}=\{s_a>0\}$; and vector fields $v_a$ with $|v_a|_h<1$. The velocity of the body is $u_a=(1-|v_a|_h^2)^{-1/2}(\nn+v_a)$ with the future unit normal $\nn$ of $\Sigma$. The constraints are required for $T=\sum_a\rho_au_au_a$, with the convention $k(X,Y)=-g(\nabla_X\nn,Y)$. A body may have several components. The values of $v_a$ outside $B_a$, and the choice of $s_a$ among the functions that define $B_a$, have no physical meaning; they make the topology simple, and Remark~\ref{rem:topology} says that they do not matter.

$\Dc_N$ is the set of these data, with the following topology $\Tc$. Let $K\subset\Sigma$ be a compact set that contains the bodies of $D$ in its interior, and $\epsilon>0$. A datum $D'$ is close to $D$ if its bodies lie in $K$ and if on $K$ the fields of $D'$ are $\epsilon$-close to those of $D$, $h$ in $C^6$, $k,v_a,s_a$ in $C^5$ and $\rho_a$ in $C^4$. Nothing is required outside $K$.

An \emph{$N$-stream development} of $D$ is a smooth globally hyperbolic spacetime $(M_*,g_*)$ with Cauchy surface $\Sigma$, with smooth functions $\rho_a\ge0$ and smooth future unit fields $u_a$ on open sets $O_a$, such that the data on $\Sigma$ are the given ones and
\begin{equation}\label{eq:streams}
G=8\pi\sum_a\rho_au_au_a,\qquad u_a^c\nabla_cu_a=0,\qquad\nabla_c(\rho_au_a^c)=0 .
\end{equation}
Here $W_a=\{\rho_a>0\}$, and $\overline{W_a}$ is the union of the geodesics that start in $B_a$ with the velocity $u_a$. This set is closed, because $B_a$ is compact and proper times are bounded in the compact sets $J^-(x)\cap J^+(\Sigma)$ and $J^+(x)\cap J^-(\Sigma)$. $O_a$ is a neighbourhood of $\overline{W_a}$ made of geodesics that start on $\Sigma$ near $B_a$; there $s_a$ is extended by $u_a(s_a)=0$, so that $W_a=\{s_a>0\}$. Far from the body the geodesics of $v_a$ may focus, and nothing is asked of them. In such a development the bodies pass through each other without interaction except gravity. By Theorem~\ref{thm:W}\ref{W:global} one exists for every $D\in\Dc_N$. If bodies meet before $\Sigma$, we remove the causal past of these points from $M_*$. What remains is again an $N$-stream development, since the removed set is closed and does not meet $\Sigma$. So \emph{we always assume that no two bodies meet in $J^-(\Sigma)$.} Let
\[
\Xc=\bigcup_{a<b}\overline{W_a}\cap\overline{W_b}\ \subset I^+(\Sigma),
\]
a closed set. Outside $\Xc$ at most one stream is present near each point; there $(M_*,g_*)$ is a smooth solution of \eqref{eq:dust} with one velocity.

\begin{definition}\label{def:contact}
A point $p\in\Xc$ is a \emph{first contact} if $J^-(p)\cap\Xc=\{p\}$. It is \emph{regular} if exactly two bodies meet at $p$, say $p\in\overline{W_1}\cap\overline{W_2}$, and at $p$
\begin{itemize}[leftmargin=2.7em]
\item[(C1)] $ds_1$ and $ds_2$ are linearly independent, and the plane $V:=\ker ds_1\cap\ker ds_2$ is spacelike;
\item[(C2)] $\nu_1:=u_2(s_1)>0$ and $\nu_2:=u_1(s_2)>0$.
\end{itemize}
$\Uc_N\subset\Dc_N$ is the set of all data that have an $N$-stream development with a regular first contact.
\end{definition}

If $\Xc$ is not empty, there are first contacts: a time function has a minimum on the compact set $J^-(x)\cap\Xc$ for $x\in\Xc$. Condition (C2) says that the surfaces meet with a normal relative velocity.

\subsection{Futures}\label{sec:futuresdef}
Let $D\in\Dc_N$ have the $N$-stream development $M_*$. We keep the past side $P^-:=J^-(\Sigma)\subset M_*$ fixed. A \emph{future} of $D$ is a weak solution $M$ that is globally hyperbolic with Cauchy surface $\Sigma$ and has $J^-(\Sigma)=P^-$, metric and matter included. Replacing ``weak solution'' by ``weak solution that conserves rest mass'' or by ``averaged solution'' we obtain futures in the classes (R) and (A); in all definitions below one of the three classes is fixed. Since $\Sigma$ is connected, futures are connected. An open part $W$ of a future $M$ \emph{embeds} in a future $M'$ if there is an injective isometric map $W\to M'$ that preserves the direction of time, carries $J$ to $J$ and is the identity on $W\cap P^-$. We say that $M'$ \emph{contains} $M$ if $M$ embeds in $M'$. A future is \emph{maximal} in its class if each embedding of it into another future of the class is surjective. An open $W\subset M$ \emph{contains its own past} if $J^-(W)\cap J^+(\Sigma)\subset W$.

We quote causality theory for $C^{1,1}$ metrics. By $x\ll y$ and $x\le y$ we mean $y\in I^+(x)$ and $y\in J^+(x)$.
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=2.9em]
\item\label{K1} $x\le y\ll z$ and $x\ll y\le z$ imply $x\ll z$; the relation $\ll$ is open; $J^\pm(A)\subset\overline{I^\pm(A)}$ \cite[Proposition~3.6, Corollaries~3.12 and~3.16]{KunzingerEtAl2014}.
\item\label{K2} A spacetime with a Cauchy surface is globally hyperbolic and strongly causal; the relation $\le$ is closed; $J^+(K_1)\cap J^-(K_2)$ is compact for compact $K_1,K_2$; an inextendible causal curve leaves every compact set; there is a smooth time function \cite[Theorem~5.7, Propositions~5.6, 3.3 and~3.5, Corollaries~3.4 and~5.8]{Saemann2016}.
\item\label{K3} If $\Sigma$ is a spacelike Cauchy surface of $M$, then $M$ is the disjoint union of $I^-(\Sigma)$, $\Sigma$ and $I^+(\Sigma)$ \cite[Lemmas~5.4 and~5.5]{Saemann2016}, and $J^-(x)\cap J^+(\Sigma)$ is compact for every $x$.
\end{enumerate}
The last statement holds because the set is closed, and if it contained points $y_j$ without a limit point, causal curves from $x$ to $y_j$ would have a limit curve from $x$ that is inextendible to the past and stays in $J^+(\Sigma)$ \cite[Theorem~1.5]{Saemann2016}; but such a curve has to enter $I^-(\Sigma)$. A consequence of \ref{K1}--\ref{K3}: \emph{if $F\subset J^+(\Sigma)$ is closed, $J^+(F)$ is closed.} For let $x_j\to x$, $x_j\ge y_j\in F$ and $\hat x\gg x$. For large $j$ the points $y_j$ lie in the compact set $J^-(\hat x)\cap J^+(\Sigma)$; a limit point $y$ is in $F$, and $y\le x$.

\begin{lemma}[uniqueness of isometric maps]\label{lem:UI}
Two isometric maps from a connected manifold with a $C^{1,1}$ metric into another one are equal if they agree at one point together with their differentials.
\end{lemma}
\begin{proof}
An isometric map $\psi$ satisfies $\partial_a\partial_b\psi^c=\Gamma^d_{ab}\partial_d\psi^c-\Gamma'^c_{de}(\psi)\,\partial_a\psi^d\partial_b\psi^e$. Along curves this is an ordinary differential equation for $(\psi,\partial\psi)$ with a Lipschitz continuous right side.
\end{proof}

The same equation shows that isometric maps with bounded differential are $C^{2,1}$.

\begin{lemma}[images are past sets]\label{lem:pastset}
Let $\chi:M\to M'$ be an embedding of one future into another. Then $J^-(\chi(M))\subset\chi(M)$. Moreover the embedding is unique.
\end{lemma}
\begin{proof}
Let $c'$ be a causal curve to the past from $\chi(x)$. If it meets $P^-$, it stays in $P^-=\chi(P^-)$ from then on. Suppose that it leaves $\chi(M)$ before that, and let $r_*$ be the first parameter at which it is not in $\chi(M)$. For $r<r_*$ the curve $c=\chi^{-1}\circ c'$ is causal and stays in $J^-(x)\cap J^+(\Sigma)$, which is compact by \ref{K3}. So $c(r_j)\to x_*\in M$ for some $r_j\to r_*$, and $c'(r_*)=\chi(x_*)\in\chi(M)$, a contradiction. The embedding is unique by Lemma~\ref{lem:UI}, because it is the identity on $I^-(\Sigma)\ne\emptyset$ and $M$ is connected.
\end{proof}

\begin{lemma}[maximal futures]\label{lem:zorn}
In each of the three classes every future is contained in a maximal one.
\end{lemma}
\begin{proof}
Manifolds have at most the cardinality of the continuum, so the futures of $D$, up to isometries that are the identity on $P^-$ and carry $J$ to $J$, form a set. It is ordered by ``$M'$ contains $M$'': if two futures contain each other, the compositions of the embeddings are the identity by Lemma~\ref{lem:pastset}. Let a totally ordered family be given. As embeddings are unique, they are compatible, and the members can be regarded as open parts of their union $X$. Two points of $X$ lie in one member, so $X$ is Hausdorff. By the remark after Definition~\ref{def:sol} $X$ is a solution in the class.

\emph{$\Sigma$ is a Cauchy surface of $X$.} Let $c$ be an inextendible causal curve in $X$. Followed to the past from a point of a member, it stays in this member by Lemma~\ref{lem:pastset}. If $c$ has a point in $J^+(\Sigma)$, its past part is a curve in one member that is inextendible to the past there, so it meets $\Sigma$. If it has no such point, it is contained in $I^-(\Sigma)$ and inextendible in every member, which is impossible. It meets $\Sigma$ only once, because the part before a second meeting lies in one member.

\emph{$X$ has a countable base.} This is Geroch's theorem \cite{Geroch1968}; its proof needs only a continuous connection. The canonical form and the connection form are a continuous parallelisation of the bundle of frames over $X$. They define a continuous Riemannian metric on it. So each component of the bundle is metrizable, connected and locally compact, and therefore it has a countable base. The projection to $X$ is continuous, open and, on a component, surjective.

So $X$ is a future that contains all members, and Zorn's lemma applies.
\end{proof}

\subsection{From averages to exact solutions}\label{sec:flex}
For a timelike vector field $J$ let $|\cdot|_J$ be the norm of tensors that is the Euclidean norm of the components in an orthonormal frame with first vector $J/|J|$, and let $\ang(J,J')$ be the hyperbolic angle between two future timelike vectors.

\begin{definition}\label{def:strict}
A \emph{strict subsolution} for dust on an open set $\Omega\subset\RR^4$ is a smooth Lorentzian metric $g_0$ with a smooth timelike vector field $J_0$ such that $\nabla_aJ_0^a=0$ and, with $n:=-\tr T[g_0]$,
\[
n>0,\qquad|J_0|>n,\qquad A_0:=T[g_0]-\tfrac1n\,J_0J_0>0 .
\]
\end{definition}

This is \cite[Definition~2.2]{Paper1} for the law of dust, $p=0$ and $\eps=n=s$, see \cite[Example~2.3]{Paper1}.

\begin{theorem}[{\cite[Theorem~B and Lemma~5.4]{Paper1}}]\label{thm:flex}
Let $(g_0,J_0)$ be a strict subsolution for dust on $\Omega$, and $\eta_0:\Omega\to(0,1)$ continuous. There are a Lorentzian metric $g\in C^2(\Omega)$ and a continuous unit timelike vector field $u$ with
\begin{enumerate}
\item\label{flex:eq} $G^{ab}[g]=8\pi n\,u^au^b$ at every point of $\Omega$;
\item\label{flex:cons} $\nabla_a(nu^a)=0$ in the sense of distributions;
\item\label{flex:close} $|g-g_0|+|\partial g-\partial g_0|\le\eta_0$, and $\sg\,nu^a=\sgo\,J_0^a+\partial_b\beta^{ab}$ with a continuous antisymmetric $\beta$, $|\beta|\le\eta_0$; moreover $J_0$ is timelike for $g$ and $g(u,J_0)<0$.
\end{enumerate}
Suppose in addition that on all of $\Omega$, with one constant $K_0$,
\begin{equation}\label{eq:bdcond}
\tr A_0\ge\frac{|A_0|}{K_0},\qquad|A_0|\le K_0n,\qquad|J_0|\le K_0n
\end{equation}
in the norm $|\cdot|_{J_0}$. Then $g$ and $u$ can be chosen such that $|\partial^2(g-g_0)|_{J_0}\le Kn$, $\ang(J_0,u)\le K$ and $|u|_{J_0}\le K$ on $\Omega$, with a constant $K$ that depends only on $K_0$.
\end{theorem}

The density of the exact solution is the given smooth function $n$; only the velocity is not smooth. Condition \eqref{eq:bdcond} is (5.15) in \cite{Paper1}, in the case $w_0=n_0=n$ of dust. We shall extend solutions from $\Omega$ by $g_0$, and we need this for open sets whose boundary is not a hypersurface. Let $d(x)=\dist(x,\RR^4\setminus\Omega)$.

\begin{lemma}[extension by zero]\label{lem:ext}
Let $\phi\in C^2(\Omega)$ with $|\phi|+|\partial\phi|\le Kd^2$ and $|\partial^2\phi|\le K$ near a point of $\partial\Omega$. Then $\phi$, extended by $0$, is $C^{1,1}$ near this point.
\end{lemma}
\begin{proof}
The extended function has the derivative $0$ on $\partial\Omega$. If the segment from $x$ to $x'$ lies in $\Omega$, then $|\partial\phi(x)-\partial\phi(x')|\le K|x-x'|$. If not, it contains a point outside $\Omega$, so $d(x),d(x')\le|x-x'|$, and the difference is at most $2K|x-x'|^2$.
\end{proof}

\begin{lemma}[no layer]\label{lem:nolayer}
Let $\beta^{ab}$ be continuous and antisymmetric on $\Omega$, $|\beta|\le Kd^2$, and let $f^a=\partial_b\beta^{ab}$ on $\Omega$ be a function that is locally bounded up to $\partial\Omega$. Then $\partial_b(1_\Omega\beta^{ab})=1_\Omega f^a$ as distributions, and $\partial_a(1_\Omega f^a)=0$.
\end{lemma}
\begin{proof}
Let $\chi_\ell$ be smooth, $0\le\chi_\ell\le1$, $\chi_\ell=0$ where $d\le\ell$, $\chi_\ell=1$ where $d\ge2\ell$, $|\partial\chi_\ell|\le K'/\ell$. For a test function $\varphi$
\[
\int_\Omega f^a\varphi\,dx=\lim_{\ell\to0}\int\chi_\ell\varphi\,\partial_b\beta^{ab}dx=-\lim_{\ell\to0}\int\big(\varphi\,\partial_b\chi_\ell+\chi_\ell\,\partial_b\varphi\big)\beta^{ab}dx=-\int_\Omega\beta^{ab}\partial_b\varphi\,dx,
\]
because $|\beta^{ab}\partial_b\chi_\ell|\le4KK'\ell$. The last claim holds because $\beta$ is antisymmetric.
\end{proof}

\cite[Lemma~5.5]{Paper1} is a statement of the same kind for currents that vanish outside $\Omega$. Ours do not.

\section{The geometry of a first contact}\label{sec:contact}

In Sections~\ref{sec:contact} to~\ref{sec:averaged} $D\in\Uc_N$ is a datum with the $N$-stream development $(M_*,g_*)$ and the regular first contact $p$ of the bodies $1$ and $2$. We use the notation of Definition~\ref{def:contact}.

\begin{lemma}\label{lem:contact}
\begin{enumerate}
\item $s_1(p)=s_2(p)=0$.
\item There are $\alpha_1,\alpha_2>0$ such that for $\theta:=\alpha_1s_1+\alpha_2s_2$ the covector $d\theta$ is timelike at $p$ and positive on future vectors.
\item Let $y$ be smooth coordinates with $y(p)=0$ and $t:=\theta+|y|^2$. In every sufficiently small ball $B=\{|y|<r_0\}$ $t$ is a time function, $\Xc\cap B=\{s_1\ge0,\,s_2\ge0\}\cap B$, and $t\ge|y|^2$ on $\Xc\cap B$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Suppose that $s_1(p)>0$. Follow the geodesic of $u_2$ from $p$ to the past. $s_2$ is constant on it and $s_1$ is positive for a short time, so it stays in $\overline{W_1}\cap\overline{W_2}$. This contradicts $J^-(p)\cap\Xc=\{p\}$.

(ii) Let $\bar u_i$ be the orthogonal projection of $u_i$ to the plane $V^\perp$. It is future timelike, since $V$ is spacelike. Hence $\omega:=-g(\bar u_1+\bar u_2,\cdot)$ is timelike and positive on future vectors. It vanishes on $V$, so $\omega=\alpha_1ds_1+\alpha_2ds_2$ at $p$. As $u_i(s_i)=0$, inserting $u_2$ and $u_1$ gives $\alpha_1\nu_1=\omega(u_2)>0$ and $\alpha_2\nu_2=\omega(u_1)>0$.

(iii) $dt=d\theta$ at $p$. The other bodies stay away from $p$, and $\theta\ge0$ where $s_1,s_2\ge0$.
\end{proof}

\step{The region $\Mh$.} In $B$ we use $t$ as a coordinate together with the coordinates $y$ for lengths. Let $\eps_0>0$ be small, and let $C_0$ be a number with $|dy(X)|<C_0\,dt(X)$ for all future causal vectors $X$ at points of $B$, for all metrics that are $\eps_0$-close to $g_*(p)$ on $B$ in $C^0$; for small $r_0$ these include $g_*$. For small $\delta>0$ let
\begin{equation}\label{eq:region}
\begin{gathered}
\Nc=\{-\delta<t<\delta,\ |y|<4C_0\delta-C_0t\}\subset B,\qquad E=\overline{\Nc\cap\{t\ge-\tfrac\delta2\}},\\
M_-=M_*\setminus J^+(\Xc\cup E),\qquad\Mh=M_-\cup\Nc .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:region}
For small $\delta$ the following holds.
\begin{enumerate}
\item\label{region:past} $M_-$ is open, $J^-(M_-)\subset M_-$, $J^-(\Sigma)\subset M_-$, and $M_-\cap\Nc=\Nc\cap\{t<-\frac\delta2\}$.
\item\label{region:cauchy} Let $\hat g$ be a $C^{1,1}$ metric on $\Mh$ that is equal to $g_*$ on $M_-$ and $\eps_0$-close to $g_*(p)$ on $\Nc$. Then $(\Mh,\hat g)$ is globally hyperbolic with Cauchy surface $\Sigma$, and $M_-$ is a past set in it.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\Xc\cup E$ is closed and contained in $I^+(\Sigma)$. So its future is closed, and $M_-$ is an open past set that contains $J^-(\Sigma)$. Points of $\Nc$ with $t\ge-\frac\delta2$ are in $E$. Let $x\in\Nc$, $t(x)<-\frac\delta2$, and suppose that $x\in J^+(z)$ with $z\in E\cup\Xc$. By strong causality causal curves between points near $p$ stay in $B$. If $z\in E$ and $\delta$ is small, this gives $t(z)\le t(x)<-\frac\delta2$, a contradiction. If $z\in\Xc$, then $z$ lies in $J^-(\overline\Nc)\cap\Xc$. These compact sets shrink to $J^-(p)\cap\Xc=\{p\}$ for $\delta\to0$. So for small $\delta$ the point $z$ is close to $p$, the curve stays in $B$, and $0\le t(z)\le t(x)$, a contradiction.

(ii) Let a causal curve of $\hat g$ start in $\Nc$ and be followed to the past. Along it $t$ decreases and $|y|+C_0t$ does not increase. So it stays in $\{|y|<4C_0\delta-C_0t\}$, and if $t$ stayed above $-\frac\delta2$, it would have an end point in $\Nc$. Hence an inextendible curve reaches $\Nc\cap\{t<-\frac\delta2\}\subset M_-$. There $\hat g=g_*$ and $M_-$ is a past set of $M_*$, so the curve stays in $M_-$ and meets $\Sigma$. To the future, a curve that starts in $I^-(\Sigma)$ meets $\Sigma$, because until then it is in $M_-$. A curve cannot meet $\Sigma$ twice: $\Sigma$ is acausal in $M_-$, and a curve that has entered $\Mh\setminus M_-=\Nc\cap\{t\ge-\frac\delta2\}$ does not return to $M_-$, because $t$ increases along it.
\end{proof}

In $M_-$ no two bodies meet. So $(M_-,g_*)$ is a smooth solution of \eqref{eq:dust} with one velocity. Everything that follows happens in $\Nc\cap\{t\ge0\}$, a domain with one chart. Only the bodies $1$ and $2$ are present there, and by Lemma~\ref{lem:contact}
\begin{equation}\label{eq:onlyp}
\{s_1\ge0,\,s_2\ge0\}\cap\{t\le0\}\cap\Nc=\{p\},\qquad\text{in particular}\quad\rho_1\rho_2=0\ \text{ for }t\le0 .
\end{equation}

\section{Averaged solutions: two bodies that scatter}\label{sec:average}

\subsection{Velocities}
The new streams have to run away from both surfaces, and their velocities have to surround the mean velocity of the two bodies.

\begin{lemma}\label{lem:hull}
Let $H_+$ be the set of all future unit timelike $w\in T_pM_*$ with $w(s_1)>0$ and $w(s_2)>0$. Then $P:=\frac12(u_1+u_2)$ is an interior point of the convex hull of $H_+$ in $T_pM_*$.
\end{lemma}
\begin{proof}
If not, there is an affine function $\ell=L+c\not\equiv0$, $L$ linear, with $\ell\ge0$ on $H_+$ and $\ell(P)\le0$. By (C2) and $u_i(s_i)=0$ the vectors $u_1$ and $u_2$ are in the closure of $H_+$. So $\ell(u_1)=\ell(u_2)=0$, that is, $L(u_1)=L(u_2)=-c$. Near $u_1$ the closure of $H_+$ is $\{w(s_1)\ge0\}$ in the hyperboloid, and $\ell$ has its minimum at $u_1$. Hence $L=\mu_1ds_1$ on $u_1^\perp$ with $\mu_1\ge0$, and with $u^\flat=g(u,\cdot)$
\[
L=\mu_1\,ds_1+c\,u_1^\flat,\qquad\text{and in the same way}\qquad L=\mu_2\,ds_2+c\,u_2^\flat,\quad\mu_2\ge0 .
\]
Let $\gamma=-g(u_1,u_2)>1$. The second expression at $u_1$ gives $-c=\mu_2\nu_2-c\gamma$, so $c(\gamma-1)=\mu_2\nu_2\ge0$. If $c=0$, then $\mu_2=0$, $L=0$ and $\ell=0$, a contradiction. Let $c>0$. Take $0\ne z\in V$ with $L(z)\le0$. Since $V$ is spacelike, there is a smallest $\tau>0$ for which $q=u_1+u_2+\tau z$ is null, and $q$ is future directed. We have $L(q)\le-2c$. For $\epsilon>0$ let $w_\epsilon$ be the unit vector in the direction of the timelike vector $q+\epsilon u_1$. It is in $H_+$, because $w_\epsilon(s_1)$ and $w_\epsilon(s_2)$ are positive multiples of $\nu_1$ and $(1+\epsilon)\nu_2$. For $\epsilon\to0$ the length of $q+\epsilon u_1$ tends to $0$, so $L(w_\epsilon)\to-\infty$. This contradicts $\ell\ge0$ on $H_+$.
\end{proof}

So there are finitely many $w_1^0,\dots,w_m^0\in H_+$ that are not contained in an affine hyperplane, and numbers $c_j^0>0$ with $\sum_jc_j^0=1$ and $\sum_jc_j^0w_j^0=P$. For velocities $v=(u_1,u_2,w_1,\dots,w_m)$ at points near $p$, close to $(u_1(p),u_2(p),w_1^0,\dots,w_m^0)$, let $\mathsf M(v)$ be the $5\times m$ matrix with the columns $(1,w_j)$, $\mathsf b(v)=(1,\frac12(u_1+u_2))$, and
\[
c(v)=c^0+\mathsf M^T(\mathsf M\mathsf M^T)^{-1}(\mathsf b-\mathsf Mc^0).
\]
$\mathsf M$ has rank $5$. So $c_j(v)$ is a smooth function of the components, it is positive near the base point, and identically
\begin{equation}\label{eq:mean}
\sum_jc_j(v)=1,\qquad\sum_jc_j(v)\,w_j=\tfrac12(u_1+u_2).
\end{equation}

\subsection{The system}
The unknowns are $g$, the two bodies $(\rho_i,u_i)$, $i=1,2$, and the new streams $(r_j,w_j)$, $j\le m$. Let $\lambda\in[0,1]$ be a constant. On $\Nc\cap\{t\ge0\}$ we consider
\begin{equation}\label{eq:scatter}
\begin{gathered}
G=8\pi T,\qquad T=\sum_i\rho_iu_iu_i+\sum_jr_jw_jw_j,\qquad\text{all velocities geodesic,}\\
\nabla_a(\rho_iu_i^a)=-\tfrac12\Sc,\qquad\nabla_a(r_jw_j^a)=c_j\,\Sc,\qquad\Sc=\lambda\rho_1\rho_2 .
\end{gathered}
\end{equation}
By \eqref{eq:mean} $\nabla_aT^{ab}=\Sc\,\big({-\frac12}(u_1+u_2)+\sum_jc_jw_j\big)^b=0$, and $\nabla_aJ^a=0$ for
\begin{equation}\label{eq:J}
J=\sum_i\rho_iu_i+\sum_jr_jw_j .
\end{equation}
On $\{t=0\}$ we prescribe for $g$, $\rho_i$, $u_i$ the values of the $N$-stream development, $r_j=0$, and for $w_j$ smooth unit fields close to $w_j^0$. In Section~\ref{sec:use} we derive from Theorem~\ref{thm:W} that for every $\lambda\in[0,1]$ there is a $C^\infty$ solution near $p$ in $\{t\ge0\}$, in a region that depends neither on $\lambda$ nor on $\delta$, and that it depends continuously on $\lambda$ in $C^\infty$. So for small $\delta$ it is defined on $\Nc\cap\{t\ge0\}$ for all $\lambda$, and there it is as close as we like to the data at $p$, so that \eqref{eq:mean} applies. We denote its metric by $g_\lambda$ and its current by $J_\lambda$. For $t\le0$ we have $\rho_1\rho_2=0$. So there $g_*$, $\rho_i$, $u_i$ with $r_j=0$, and $w_j$ continued by geodesics, satisfy \eqref{eq:scatter} as well, and all derivatives at $t=0$ agree, since they are determined by the data and the equations. Hence, with $g_\lambda:=g_*$ and $J_\lambda:=\sum_a\rho_au_a$ on $M_-$ and for $t\le0$, $g_\lambda$ and $J_\lambda$ are $C^\infty$ on $\Mh$. For small $\delta$ $g_\lambda$ is $\eps_0$-close to $g_*(p)$ on $\Nc$. The function $s_i$ is now transported by the velocity $u_i$ of this solution. For $\lambda=0$ the bodies pass freely through each other.

\begin{proposition}\label{prop:average}
For small $\delta$ and every $\lambda\in(0,1]$ the following holds. Let
\[
\Omega=\{s_1>0,\,s_2>0\}\cap\Nc,\qquad\Cc=\{s_1=s_2=0\}\cap\Nc .
\]
\begin{enumerate}
\item\label{av:support} $\{\rho_i>0\}=\{s_i>0\}$ for $i=1,2$; $r_j>0$ in $\Omega$ and $r_j=0$ elsewhere. So outside $\Omega$ $(g_\lambda,J_\lambda)$ is a smooth solution with at most one stream.
\item\label{av:edge} $\Cc$ is a smooth spacelike surface through $p$, closed in $\Mh$ and acausal, and $\Cc\subset\overline\Omega\cap\Mh=\{s_1\ge0,\,s_2\ge0\}\cap\Nc\subset J^+(\Cc)$.
\item\label{av:strict} $(g_\lambda,J_\lambda)$ is a strict subsolution on $\Omega$ with $n=\sum_i\rho_i+\sum_jr_j$, and \eqref{eq:bdcond} holds on all of $\Omega$ with one constant $K_0$, which does not depend on $\lambda$.
\end{enumerate}
\end{proposition}
\begin{proof}
If $\delta$ is small, the fields $ds_i$, $u_i$, $w_j$ on $\Nc$ are as close as we like to their values at $p$, uniformly in $\lambda$, because they are uniformly continuous in $\lambda$ and the point (Section~\ref{sec:use}). So $u_2(s_1)$, $u_1(s_2)$ and $w_j(s_i)$ are bounded below by a positive constant, the $w_j$ are not contained in an affine hyperplane, $c_j>0$, and $d\theta$, $\theta=\alpha_1s_1+\alpha_2s_2$, is timelike.

(i) The equation $\nabla_a(\rho_1u_1^a)=-\frac12\lambda\rho_2\,\rho_1$ is linear in $\rho_1$. So the sign of $\rho_1$ is constant on the lines of $u_1$, and so is the sign of $s_1$; the same holds for $\rho_2$. On a line of $w_j$ the function $r_j$ satisfies $w_j(r_j)=-r_j\nabla_aw_j^a+c_j\Sc$, and $r_j=0$ at $t=0$. Let $x\in\Omega$. Just before $x$ the line of $w_j$ through $x$ is in $\Omega$, where $\Sc>0$. So $r_j(x)>0$. Conversely, if $r_j(x)>0$, the line has met $\Omega$ before $x$. As $s_1$ and $s_2$ increase along it, $x\in\Omega$.

(ii) $ds_1$ and $ds_2$ are independent, so $\Cc$ is a smooth surface and $\overline\Omega\cap\Nc=\{s_1,s_2\ge0\}\cap\Nc$. By \eqref{eq:onlyp} these sets lie in $\{t\ge0\}$. Since $\overline{\Nc\cap\{t\ge0\}}\subset E$ does not meet $M_-$, they are closed in $\Mh$. The tangent planes of $\Cc$ are spacelike, because $V$ is. Let a future causal curve start on $\Cc$. It does not enter the past set $M_-$, so it stays in $\Nc$. There $\theta$ increases strictly along it, and $\theta=0$ on $\Cc$. So $\Cc$ is acausal. Let $x\in\overline\Omega\cap\Mh$. Follow the line of $u_1$ to the past. $s_1$ is constant on it, and $s_2$ decreases at a rate that is bounded below. By \eqref{eq:onlyp} the line cannot reach $t=0$ while $s_2>0$. So it reaches a point with $s_2=0$ and $s_1=s_1(x)\ge0$. From there follow the line of $u_2$: $s_2=0$ on it, and $s_1$ decreases to $0$. The curve ends on $\Cc$.

(iii) Denote all densities in $\Omega$ by $\mu_a$ and all velocities by $\vv_a$. By \eqref{eq:mixture} $n=\sum_a\mu_a$ and
\begin{equation}\label{eq:stress}
A_0=T-\tfrac1n\,J_\lambda J_\lambda=\frac1{2n}\sum_{a,b}\mu_a\mu_b\,(\vv_a-\vv_b)(\vv_a-\vv_b),\qquad\tr A_0=\tfrac1n\big(|J_\lambda|^2-n^2\big).
\end{equation}
In $\Omega$ all $\mu_a$ are positive. If $A_0(\xi,\xi)=0$, then $\xi$ has the same value on all $w_j$, which are not contained in an affine hyperplane, so $\xi=0$. Hence $A_0>0$. The difference of two different future unit vectors is spacelike, and on a compact set of such vectors $g(\vv-\vv',\vv-\vv')\ge c\,|\vv-\vv'|^2$ with a constant $c>0$. So $\tr A_0\ge c\,|A_0|$, and in particular $\tr A_0>0$, that is, $|J_\lambda|>n$. The bounds $|A_0|\le Cn$ and $|J_\lambda|\le Cn$ are clear from the formulas. All velocities and metrics lie in compact sets that do not depend on $\lambda$, so the constants are uniform in $\Omega$ and in $\lambda$. Here the norm was a Euclidean norm in the chart. Since $J_\lambda/n$ is a convex combination of the $\vv_a$, the direction of $J_\lambda$ stays in a compact set of timelike directions, and the norm $|\cdot|_{J_\lambda}$ is equivalent to it. The fields are smooth, and $\nabla_aJ_\lambda^a=0$.
\end{proof}

The estimates use nothing about the densities, since only their ratios enter in \eqref{eq:stress}. $\rho_1$ and $\rho_2$ may vanish at the surfaces in any way, also with infinitely many smaller and smaller oscillations. For two streams alone \eqref{eq:stress} is \eqref{eq:rankone}, and $A_0$ has rank one. This is why the further streams are needed.

\begin{remark}\label{rem:select}
Integrating the equation for $r_j$ along the line of $w_j$ through a point $x$ we obtain $r_j(x)\le C\lambda\sup\rho_1\rho_2$, where the supremum is taken over the part of this line between $t=0$ and $x$. So for small $\lambda$, and near $p$ for every $\lambda$, only little matter is scattered. The proofs are the same if $\lambda$ is a positive smooth function on $\Nc$. Nothing in the equations for dust says at which rate the two bodies scatter.
\end{remark}

\section{The classical solution ends at the contact}\label{sec:ends}

We prove Theorem~\ref{thm:A}\ref{A:ends}. Dust carries information only with its particles. If the energy tensor is continuous, each body goes on as if the other one were not there, and then the two bodies overlap, with two velocities at one point.

\begin{proposition}\label{prop:ends}
Let $p$ be a regular first contact, and $t$ as in Lemma~\textup{\ref{lem:contact}}. Let $g$ be a $C^{1,1}$ metric near $p$ with $g=g_*$ for $t<0$. Then there are no $\rho\ge0$ and $u$ with $G^{ab}[g]=8\pi\rho u^au^b$ almost everywhere and $\nabla_a(\rho u^a)\ge0$ for which $\rho u^au^b$ has a continuous representative.
\end{proposition}
\begin{proof}
Suppose that there are. We write $T$ for the continuous representative of $T[g]$. Constants $C$ refer to compact sets, and the neighbourhood of $p$ is made smaller when needed.

\step{Preparation.} The function $\eps=-\tr T$ is continuous, and $\eps=\rho$ almost everywhere. Where $\eps>0$, $T/\eps=uu$ is continuous, and so is the future vector $u$. Let $J=\eps u$, and $J=0$ where $\eps=0$. In a Euclidean norm $|J|^2=\eps\sum_aT^{aa}$, so $J$ is continuous everywhere. At $t=0$ the metrics $g$ and $g_*$ agree with their first derivatives, and $T=\sum_i\rho_iu_iu_i$. By \eqref{eq:onlyp} $T=\rho_1u_1u_1$ and $J=\rho_1u_1$ where $t=0$ and $\rho_1>0$. Take coordinates $(t,x)$ with $p=(0,x_p)$. Points of $\{t=0\}$ are denoted by $y$, and $s_1(y)$, $\rho_1(y)$ are the values at $(0,y)$.

\step{Step 1: each body stays intact.} Let $\Psi(y,t)$ be the point at time $t$ of the geodesic of $g$ that starts at $(0,y)$ with the velocity $u_1(y)$, $U$ the field of its unit tangent vectors, and
\[
\Bc_1=\{\Psi(y,t):s_1(y)>0,\ |y-x_p|<r,\ 0\le t<\delta_1\} .
\]
\emph{If $r$ and $\delta_1$ are small, then $\eps>0$ and $u=U$ on $\Bc_1$.}

The Christoffel symbols of $g$ are Lipschitz continuous. So the positions at time $t$ of two of the geodesics differ by $(y-y')(1+O(t))$. Hence $\Psi$ is a bi-Lipschitz map onto a neighbourhood of $p$ in $\{t\ge0\}$, $\det\partial_y\Psi=1+O(t)$, $U$ is Lipschitz, and almost everywhere $U^a\nabla_aU_b=0=U^b\nabla_aU_b$. The function $b(\Psi(y,t)):=s_1(y)(r^2-|y-x_p|^2)$ is Lipschitz and positive on $\Bc_1$, $U(b)=0$, and for $\eta>0$ and fixed $t$ the set $\{b\ge\eta\}\cap\Bc_1$ is compact. Let
\[
S^a:=-(T^{ab}U_b+J^a).
\]
$S$ is continuous. Almost everywhere $S=\eps\,(-g(u,U)-1)\,u$, so $S$ is future causal or $0$, and $S=0$ on $\Bc_1$ at $t=0$. Moreover $T^{ab}\nabla_aU_b=\eps\,(u-U)^a(u-U)^b\nabla_aU_b$. In a rest frame of $U$ we have $|u-U|^2=2u^0(u^0-1)$ and $S^0=\eps(u^0-1)u^0$. Since $\nabla_aT^{ab}=0$ and $\nabla_aJ^a\ge0$,
\begin{equation}\label{eq:S}
\nabla_aS^a=-T^{ab}\nabla_aU_b-\nabla_aJ^a\ \le\ C\,S^t\qquad\text{as distributions.}
\end{equation}

\emph{Comparison.} Let $\eta>0$, $\kappa\ge0$ and $t_1<t_2$. Let $S=0$ at the time $t_1$ where $b>\eta$, and $|S(b)|\le\kappa S^t$ almost everywhere on $\{b>\eta,\ t_1<t<t_2\}$. \emph{Then $S=0$ on $\{b>\eta+\kappa(t-t_1),\ t_1\le t\le t_2\}$.} To see this let $\chi\ge0$ be smooth and nondecreasing, $\chi=0$ on $(-\infty,0]$, $\chi>0$ on $(0,\infty)$, and $f=\chi(b-\eta-\kappa(t-t_1))$. Then $S(f)\le0$. We test \eqref{eq:S} with $f$ times functions of $t$ and find that $E(t)=\int fS^t\sg\,dx$ satisfies $E(t)\le C\int_{t_1}^tE$. So $E=0$.

Let $\varphi(t)$ be the infimum of all $\eta>0$ such that $S=0$ on $\Bc_1\cap\{b>\eta\}$ up to the time $t$. Then $\varphi$ is nondecreasing and $\varphi(0)=0$. Since $S$ is causal, the hypothesis of the comparison always holds with some constant $\kappa=C_b$, so $\varphi$ is Lipschitz. Let $\varphi(t_1)=\eta_1>0$. On $\{b>\eta_1,\ t\le t_1\}$ we have $S=0$, hence $u=U$ where $\eps>0$, $T=\eps UU$, and
\begin{equation}\label{eq:massS}
0=U_b\nabla_aT^{ab}=-\nabla_a(\eps U^a).
\end{equation}
In the coordinates $(y,t)$ this says that $\eps\,U^t\sg\,\det\partial_y\Psi$ does not depend on $t$. So $\eps\ge c_1\rho_1(y)$ with a constant $c_1>0$, and $\rho_1(y)\ge m$ for some $m>0$ where $b>\eta_1$. By uniform continuity there is $\zeta>0$ such that $\eps\ge\frac12c_1m$ also on $\{b>\eta_1,\ t_1\le t\le t_1+\zeta\}$. There $u$ is uniformly continuous, and $u=U$ at $t_1$. So $|u-U|\le\omega(\zeta)$ with $\omega(\zeta)\to0$ for $\zeta\to0$, and $|S(b)|\le C\omega(\zeta)S^t$, because $U(b)=0$. The comparison gives $\varphi(t_1+\zeta)\le\eta_1+C\omega(\zeta)\zeta$. So the right derivative of $\varphi$ is $0$ wherever $\varphi>0$. The Lipschitz function $\varphi^2$ has the derivative $0$ almost everywhere, and $\varphi\equiv0$. Hence $S=0$ on $\Bc_1$. Now \eqref{eq:massS} holds on all of $\Bc_1$, so $\eps\ge c_1\rho_1(y)>0$ and $u=U$ there.

\step{Step 2: the two bodies overlap.} The same holds for the second body, with $U_2$ and $\Bc_2$; write $U_1=U$. At $p$ we have $dt=\alpha_1ds_1+\alpha_2ds_2$. So there is a vector $Y$ at $p$ with $ds_1(Y)=\frac1{2\alpha_1}$, $ds_2(Y)=\frac1{2\alpha_2}$ and $dt(Y)=1$. Let $z_\tau=p+\tau Y$ in the coordinates. The geodesic of the family $i$ through $z_\tau$ starts at a point $y_i$ of $\{t=0\}$, and $y_i=p+\tau(Y-u_i/u_i^t)+o(\tau)$. As $u_i(s_i)=0$, $s_i(y_i)=\tau\,ds_i(Y)+o(\tau)>0$ for small $\tau>0$. So $z_\tau\in\Bc_1\cap\Bc_2$, and there $U_1=u=U_2$. But $U_i(z_\tau)\to u_i(p)$ for $\tau\to0$, and $u_1(p)\ne u_2(p)$. This is a contradiction.
\end{proof}

That rest mass is transported along the geodesics before the bodies overlap is a result of this proof and not an assumption. If rest mass could be destroyed, the term $-\nabla_aJ^a$ in \eqref{eq:S} would be a source of $S$, and the argument would fail.

Proposition~\ref{prop:ends} excludes only futures with a continuous energy tensor. Whether these data have a distinguished future with a piecewise continuous one is not treated in this paper. We only note where the energy tensor of a weak solution can jump. Let $T=\rho uu$ have continuous limits $T_\pm=\rho_\pm u_\pm u_\pm$ from the two sides of a hypersurface of class $C^1$ with the conormal $\xi$. Since $T$ is bounded and $\nabla_aT^{ab}=0$ as a distribution, $T_+^{ab}\xi_a=T_-^{ab}\xi_a$, that is, $\rho_+u_+(\xi)\,u_+=\rho_-u_-(\xi)\,u_-$. If this vector is not zero, then $u_+=u_-$, because both are future unit vectors, and $\rho_+=\rho_-$. So the energy tensor can jump only where no matter crosses the hypersurface.

\section{Exact solutions and maximal futures}\label{sec:futures}

Fix $\lambda\in(0,1]$ and write $g_0=g_\lambda$, $J_0=J_\lambda$ for the averaged solution of Proposition~\ref{prop:average}, with the sets $\Omega$ and $\Cc$ and the density $n$ there. Distances are taken in the chart of $\Nc$.

\subsection{Fillings}
Let $\Omega'$ be $\Omega$, or $\Omega$ without the boundary spheres of a family of balls with disjoint closures in $\Omega$ that is locally finite in $\Omega$. By \eqref{eq:bdcond} on $\Omega$ the same condition holds on $\Omega'$ with the same constant $K_0$, also near the spheres. Let $\eta_0:\Omega'\to(0,1)$ be continuous with
\begin{equation}\label{eq:eta}
\eta_0\le\eta\,\min\big(1,\dist(\cdot,\partial\Omega')^2\big),
\end{equation}
where $\eta>0$ is a small constant. Theorem~\ref{thm:flex} with all its bounds gives solutions $(g,u)$ on $\Omega'$; on each component of $\Omega'$ the solution may be chosen separately. Outside $\Omega'$ we put $g=g_0$ and $\rho u=J_0$; on the spheres, a null set, the value of $u$ does not matter. The result is called a \emph{filling}.

\begin{proposition}\label{prop:fillings}
For small $\eta$ every filling has the following properties.
\begin{enumerate}
\item\label{fill:future} It is a future of $D$ on $\Mh$ in all three classes. The metric is $C^{1,1}$, $\rho=n\in C^\infty(\Mh)$, and $\nabla_a(\rho u^a)=0$.
\item\label{fill:cone} $\Cc$ is acausal, $\Cc\subset\overline\Omega\cap\Mh\subset J^+(\Cc)$, and $J^-(p)\setminus\{p\}$ does not meet $J^+(\Cc)$.
\item\label{fill:same} The set $J^+(\Cc)$, and hence $M_0=\Mh\setminus J^+(\Cc)$, is the same for all fillings. On $M_0$ every filling is equal to $(g_0,J_0)$, and each point of $M_0$ has a neighbourhood with vacuum or with one stream with a smooth velocity.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $\phi=g-g_0$ on $\Omega'$. By \eqref{eq:eta} $|\phi|+|\partial\phi|\le\dist(\cdot,\partial\Omega')^2$, and $\partial^2\phi$ is bounded. By Lemma~\ref{lem:ext} $\phi$, extended by $0$, is $C^{1,1}$ on $\Mh$. Its second derivatives vanish almost everywhere where $\phi=0$. So Einstein's equations hold almost everywhere: on $\Omega'$ by Theorem~\ref{thm:flex}, and outside $\Omega$ because $(g_0,J_0)$ is a solution with at most one stream there. The density is $n$ on $\Omega'$ and $n=-\tr T[g_0]$ elsewhere, which is one smooth function. The function $f^a=\partial_b\beta^{ab}=\sg\,nu^a-\sgo J_0^a$ is bounded near points of $\partial\Omega'\cap\Mh$, because $|u|_{J_0}\le K$. By Lemma~\ref{lem:nolayer} $\sg\,\rho u^a=\sgo\,J_0^a+\partial_b(1_{\Omega'}\beta^{ab})$ on $\Nc$, so the divergence of $\rho u$ is that of $J_0$, which is $0$. $u$ is future directed since $g(u,J_0)<0$. Finally $g=g_*$ on $M_-$, and $g$ is $\eps_0$-close to $g_*(p)$ on $\Nc$ for small $\delta$ and $\eta$. So $\Sigma$ is a Cauchy surface by Lemma~\ref{lem:region}\ref{region:cauchy}, and $J^-(\Sigma)=P^-$ because $J^-(\Sigma)\subset M_-$.

(ii) For small $\eta$ the covector $d\theta$ is timelike for $g$ as well. So $\Cc$ is acausal for $g$ by the argument in the proof of Proposition~\ref{prop:average}\ref{av:edge}, and the curves constructed there from points of $\overline\Omega$ to $\Cc$ are timelike for $g$. If $y\ne p$ were a point of $J^-(p)\cap J^+(\Cc)$, there would be a causal curve from a point $c\in\Cc$ through $y$ to $p$. As $\Cc$ is acausal, $c=p$, and the curve would be closed.

(iii) Let $g$ and $\tilde g$ be the metrics of two fillings, and $x\in J_g^+(\Cc)$. If $x\in\overline\Omega$, then $x\in J^+_{\tilde g}(\Cc)$ by (ii). If not, take a causal curve of $g$ from $\Cc\subset\overline\Omega$ to $x$ and its last point $y$ in $\overline\Omega$. Then $y\in J^+_{\tilde g}(\Cc)$, and after $y$ the metrics are equal, so $x\in J^+_{\tilde g}(\Cc)$. Since $\overline\Omega\cap\Mh\subset J^+(\Cc)$, fillings are equal to $(g_0,J_0)$ on $M_0$. By Proposition~\ref{prop:average}\ref{av:support} and \ref{av:edge} at most one of $s_1\ge0$, $s_2\ge0$ holds at each point of $M_0\cap\Nc$, and $r_j=0$ there; in $M_-$ no two bodies meet.
\end{proof}

At points of $\Cc$ the last statement fails. If $x\in\Cc$, then on the lines of $u_1$ and $u_2$ through $x$, slightly before $x$, only one body is present, and its matter is arbitrarily close to these lines. So near $x$ there are open sets with matter of velocity close to $u_1(x)$, and others with matter of velocity close to $u_2(x)\ne u_1(x)$.

$J^+(\Cc)$ is closed in $\Mh$, as $\Cc$ is closed and contained in $I^+(\Sigma)$. So $M_0$ is open, and it is a past set. Every point $x$ of $M_0$ after $\Sigma$ is joined to $\Sigma$ by a timelike curve in $J^-(x)\subset M_0$. So $M_0$ is connected.

\begin{lemma}[two fillings of a ball]\label{lem:ball}
There is $R_0>0$ such that the following holds for every ball $\bb$ with $\overline\bb\subset\Omega$ and radius less than $R_0$. Let $g^{(i)}$, $i\in\NN$, be metrics on $\bb$ from Theorem~\textup{\ref{thm:flex}} with its bounds and with $\eta_0\le2^{-i}\min(1,\dist(\cdot,\partial\bb)^2)$, extended by $g_0$. For every $i$ there is $i'>i$ such that no bijective $C^2$ map $\xi$ of $\overline\bb$ with $\xi=\id$ and $d\xi=1$ on $\partial\bb$ satisfies $\xi^*g^{(i')}=g^{(i)}$.
\end{lemma}
\begin{proof}
Suppose that there are such maps $\xi_k$ with $\xi_k^*g^{(k)}=g^{(i)}$ for all $k>i$. Then $\partial\partial\xi_k=\Gamma^{(i)}\partial\xi_k-\Gamma^{(k)}(\xi_k)\,\partial\xi_k\partial\xi_k$, and the Christoffel symbols are bounded by one constant that does not depend on the ball. Integrate from $\partial\bb$, where $\partial\xi_k=1$. If the radius is small, $|\partial\xi_k|\le2$, and the same holds for the inverse maps. So the second derivatives are bounded, and for a subsequence $\xi_k\to\xi_0$ in $C^1$. $\xi_0$ is bijective and $\xi_0^*g_0=g^{(i)}$. By the equation for $\partial\partial\xi_0$, in which $g^{(i)}$ is $C^2$ and $g_0$ is smooth, $\xi_0\in C^3(\bb)$. So $T[g^{(i)}]=\xi_0^*T[g_0]$ in $\bb$. But $T[g^{(i)}]=nuu$ has rank $1$, and $T[g_0]>\frac1nJ_0J_0\ge0$ is positive definite.
\end{proof}

\subsection{Maximal futures}
The following two propositions hold in each of the three classes of futures, with the same proof. By Lemma~\ref{lem:zorn} every filling is contained in a maximal future of the class.

\begin{proposition}[nothing after the contact is common to all]\label{prop:common}
Let $M$ be a maximal future that contains a filling $(\Mh,g)$. No open $W\subset M$ that contains its own past and meets $J^+(\Cc)$ embeds in all maximal futures of $D$.
\end{proposition}
\begin{proof}
Suppose that $W$ is such a set and embeds in all maximal futures. With a point of $J^+(\Cc)$ it contains a point $y\in\Cc$. By Lemma~\ref{lem:pastset} $\Mh$ is a past set in $M$. So $W\cap\Mh$ has the same properties, and we may assume $W\subset\Mh$.

\step{A neighbourhood of $y$ that is always covered.} Let $B_y\subset\Nc$ be a small coordinate ball around $y$. Let $a\ll y$ be a point close to $y$ on a timelike geodesic of $g$ that ends at $y$. As $\Cc$ is acausal, this geodesic lies in $M_0$ before $y$, by \ref{K1}. There $g=g_0$, so it is a geodesic of $g_0$, too. Let $v\in T_a\Mh$ with $\exp_a(v)=y$, for both metrics. Let $\mathsf K\subset T_a\Mh$ be a closed ball around $v$ so small that for $v'\in\mathsf K$ the geodesics $\exp_a(rv')$, $0\le r\le1$, lie in $W$ for $g$ and in $B_y$ for $g_0$, and that $\exp^{g_0}_a$ is a homeomorphism of $\mathsf K$ onto a neighbourhood of $y$. If $\tilde g$ is a $C^{1,1}$ metric on $B_y$ with $\tilde g=g_0$ near $a$ and $|\tilde g-g_0|+|\partial(\tilde g-g_0)|\le\eta$, then for small $\eta$ $|\exp_a^{\tilde g}-\exp_a^{g_0}|\le C\eta$ on $\mathsf K$. By the degree of maps there are $\eta_1>0$ and a coordinate ball $Q\subset W$ around $y$ such that $Q\subset\exp_a^{\tilde g}(\mathsf K)$ for all such $\tilde g$ with $\eta\le\eta_1$.

\step{Two futures.} As $y\in\overline\Omega$, there is a ball $\bb$ with $\overline\bb\subset\Omega\cap Q$ and radius less than $R_0$. Take fillings $(\Mh,g_1)$ and $(\Mh,g_2)$ with $\Omega'=\Omega\setminus\partial\bb$ and $\eta\le\eta_1$ that are equal on $\Omega\setminus\overline\bb$ and that are on $\bb$ two of the metrics in Lemma~\ref{lem:ball} for which there is no map $\xi$ as in this lemma. Let $M_1$ and $M_2$ be maximal futures that contain them.

\step{The contradiction.} Let $\chi_i:W\to M_i$ be embeddings. Every point of $W\cap M_0$ after $\Sigma$ is joined to $\Sigma$ by a timelike curve in $W\cap M_0$, and $\chi_i$ is the identity on $W\cap P^-$. So by Lemma~\ref{lem:UI} $\chi_i=\id$ on $W\cap M_0$, where $M_0\subset\Mh\subset M_i$. This set contains $a$. Hence $\chi_i(\exp_a^g(v'))=\exp_a^{g_i}(v')$ for $v'\in\mathsf K$, and $Q\subset\chi_i(W)$. Let $\xi=\chi_2\circ\chi_1^{-1}$ on $\chi_1(W)\supset Q$. Then $\xi=\id$ on the non-empty open set $Q\cap M_0$. On the connected set $Q\setminus\overline\bb$ the two metrics are the same. So $\xi=\id$ there by Lemma~\ref{lem:UI}, and $\xi=\id$, $d\xi=1$ on $\partial\bb$.

\emph{We have $\xi(\bb)=\bb$.} The set $\xi(\bb)$ is open and connected. Its closure in $M_2$ is $\xi(\bb)\cup\partial\bb$, and $\xi(\bb)$ does not meet $\partial\bb$, since $\xi$ is injective. So $\xi(\bb)$ is a component of $M_2\setminus\partial\bb$. Every component other than $\bb$ has boundary points on $\partial\bb$, because $M_2$ is connected. So it contains points of $Q\setminus\overline\bb=\xi(Q\setminus\overline\bb)$, and these are not in $\xi(\bb)$.

Hence $\xi$ is a bijective $C^2$ map of $\overline\bb$ with $\xi^*g_2=g_1$, $\xi=\id$ and $d\xi=1$ on $\partial\bb$. There is no such map.
\end{proof}

The hypothesis that $W$ contains its own past is needed in this proof. Fillings are equal outside $\overline\Omega$, and a part of $J^+(\Cc)$ lies outside $\overline\Omega$. Nothing is proved here about regions that do not contain their own past.

\begin{proposition}[a continuum]\label{prop:continuum}
There is a family of maximal futures $M_\sigma$, $\sigma\in\{0,1\}^\NN$, each of which contains a filling, such that for $\sigma\ne\sigma'$ no isometry $M_\sigma\to M_{\sigma'}$ is the identity on $P^-$.
\end{proposition}
\begin{proof}
Let $\bb_j$, $j\in\NN$, be balls of radius less than $R_0$ with disjoint closures in $\Omega$ that are locally finite in $\Omega$ and converge to one point $x_\infty\in\Cc$. Let $\Omega'=\Omega\setminus\bigcup_j\partial\bb_j$. For $\sigma\in\{0,1\}^\NN$ let $(\Mh,g_\sigma)$ be the filling that is one fixed solution on $\Omega\setminus\bigcup_j\overline{\bb_j}$ and in $\bb_j$ one of two solutions as in Lemma~\ref{lem:ball}, chosen by $\sigma_j$. Let $M_\sigma\supset(\Mh,g_\sigma)$ be maximal, and $\xi:M_\sigma\to M_{\sigma'}$ an isometry that is the identity on $P^-$. The set $\Mh\setminus(\{x_\infty\}\cup\bigcup_j\overline{\bb_j})$ is open and connected, and the two metrics are the same on it. So $\xi=\id$ on it by Lemma~\ref{lem:UI}. As in the last proof $\xi(\bb_j)=\bb_j$ for all $j$. By Lemma~\ref{lem:ball} $\sigma_j=\sigma'_j$ for all $j$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}\ref{A:futures}}]
Fix $\lambda$, for instance $\lambda=1$; the futures on $\Mh$ are the fillings. (a) is Proposition~\ref{prop:fillings}\ref{fill:cone} and \ref{fill:same}, (b) is Proposition~\ref{prop:ends}, (c) is Proposition~\ref{prop:fillings}\ref{fill:future} and Proposition~\ref{prop:continuum}, and (d) is Proposition~\ref{prop:common}. Everything outside $\overline\Omega$ is smooth by Proposition~\ref{prop:average}\ref{av:support}. All statements on maximal futures hold in each of the three classes. This uses only that the classes are defined by local conditions which isometries preserve (Lemma~\ref{lem:zorn}), and that fillings belong to all of them.
\end{proof}

\begin{remark}\label{rem:local}
The proof uses of the past only that $(M_-,g_*)$ is a smooth solution with one velocity, and of the two bodies only that near $p$ there are two streams, smooth for $t\le0$, with a contact as in Definition~\ref{def:contact}. So it also applies to one body of which two parts collide, for instance a horseshoe that closes. If several pairs of bodies touch for the first time at different points, it applies at each of them.
\end{remark}

\section{The averaged future is not determined}\label{sec:averaged}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}}]
(i) The matter of $(g_\lambda,J_\lambda)$ is a mixture of streams, so \eqref{eq:averaged} follows from \eqref{eq:mixture}, and $\nabla_aJ_\lambda^a=0$. By construction $(g_\lambda,J_\lambda)$ is equal to the smooth solution on $M_-$ and for $t\le0$, and this is what we mean by ``before the contact''. $\Sigma$ is a Cauchy surface by Lemma~\ref{lem:region}.

(ii) Take fillings with $\eta=2^{-i}$ in \eqref{eq:eta}, $i$ large. The bounds for the second derivatives in Theorem~\ref{thm:flex} do not depend on $\eta$, and $\rho_\lambda u_{\lambda,i}\to J_\lambda$ weakly because $\beta\to0$ and the currents are bounded.

(iii) \emph{A number that sees $\lambda$.} Let $\Omega_\lambda$ be the set $\Omega$ for the value $\lambda$, and let $\Vc=\{|y|<\epsilon\}$ be a ball around $p$ whose closure lies in $\Nc$. Its radius is fixed below, in the part on exact solutions; the choice made there does not depend on $\lambda$ or on the other choices that follow here. By Lemma~\ref{lem:contact} and (C2) there are points with $s_1,s_2>0$ as close to $p$ as we like. So we can choose a point $a_1$ with $t(a_1)=0$ and $s_1(a_1)>0$ and a proper time $\tau$ such that for $\lambda=0$ the particle of the first body that starts at $a_1$ is in $\Omega_0$ after the proper time $\tau$. Let $x_\lambda$ be the point on the geodesic of $g_\lambda$ with the same initial velocity after the same proper time. By continuity $x_\lambda\in\Omega_\lambda$ for $0\le\lambda\le\bar\lambda$, with some $\bar\lambda>0$. If $a_1$ is close to $p$ and $\tau$ and $\bar\lambda$ are small, the two lines of $u_1$ and $u_2$ from $\{t=0\}$ to $x_\lambda$ lie in $\Vc$ for all these $\lambda$. The covectors at $x_\lambda$ that annihilate $u_1$ and $u_2$ form a plane on which $g_\lambda^{-1}$ is positive definite. Let $f(\lambda)$ be the trace of the quadratic form $T[g_\lambda](x_\lambda)$ on this plane. $f$ is continuous on $[0,\bar\lambda]$. Only the new streams contribute to it. So $f(0)=0$, and $f(\lambda)>0$ for $\lambda>0$, because all $r_j$ are positive in $\Omega_\lambda$ and the $w_j$ are not all in the plane spanned by $u_1$ and $u_2$. Hence $f$ takes every value in $[0,f(\bar\lambda)]$. Let $\Lambda$ contain, for each $v\in(0,f(\bar\lambda)]$, the smallest $\lambda$ with $f(\lambda)=v$. $\Lambda$ has the cardinality of the continuum, and $f$ is injective on it. Moreover $0$ is an accumulation point of $\Lambda$: for $0<\lambda_0\le\bar\lambda$ the function $f$ takes every value in $[0,f(\lambda_0)]$ on $[0,\lambda_0]$, so for $0<v\le f(\lambda_0)$ the smallest $\lambda$ with $f(\lambda)=v$ is in $(0,\lambda_0]$.

\emph{Averaged solutions.} Let $\Phi$ be an isometry from $(\Mh,g_\lambda)$ to $(\Mh,g_{\lambda'})$ that is the identity on $P^-$. Points of $M_-$ and of $\Nc\cap\{t<0\}$ are joined to $\Sigma$ by timelike curves on which both metrics are equal to $g_*$. So $\Phi=\id$ there by Lemma~\ref{lem:UI}, and for $t=0$ by continuity, together with the differential. Hence $\Phi$ maps the line of $u_1$ that starts at $a_1$ for $g_\lambda$ to the one for $g_{\lambda'}$, so $\Phi(x_\lambda)=x_{\lambda'}$ and $d\Phi(u_1)=u_1$ there. The line of $u_2$ through $x_\lambda$ starts at a point $a_2$ with $t(a_2)=0$ and $s_2(a_2)>0$. It is mapped to the line of $u_2$ for $g_{\lambda'}$ that starts at $a_2$. So $d\Phi(u_2)=u_2$ at $x_\lambda$, and $f(\lambda)=f(\lambda')$. For $\lambda\ne\lambda'$ in $\Lambda$ this is impossible. The same argument applies to maximal averaged futures that contain $(\Mh,g_\lambda,J_\lambda)$ and $(\Mh,g_{\lambda'},J_{\lambda'})$, because $x_\lambda$ and the two lines are found from $P^-$ by geodesics, and $\Mh$ is a past set by Lemma~\ref{lem:pastset}.

\emph{Exact solutions.} Let $\lambda\ne\lambda'$ be in $\Lambda$, and suppose that there is no $i_0$ as claimed. Then there are $i_\nu,i'_\nu\to\infty$ and isometries $\Phi_\nu$ from $g_{\lambda,i_\nu}$ to $g_{\lambda',i'_\nu}$, or between maximal futures that contain them, which are the identity on $P^-$. As above $\Phi_\nu=\id$ on $\Nc\cap\{t<0\}$.

\emph{The maps $\Phi_\nu$ on one ball.} For all $\lambda\in(0,1]$ and all $i$ the Christoffel symbols of the metrics $g_\lambda$ and $g_{\lambda,i}$ are bounded on $\Nc$, and Lipschitz continuous, with one constant $C$: for $g_\lambda$ by the continuity in $\lambda$, and for $g_{\lambda,i}$ by Theorem~\ref{thm:flex}, because $K_0$ does not depend on $\lambda$. Let $a\in\Vc$ with $t(a)<0$. For one of these metrics and a vector $v$ with $|v|\le4\epsilon$ let $\exp_a(v)$ be the end point of the geodesic $y(r)$, $0\le r\le1$, with $y(0)=a$ and $y'(0)=v$. If $\epsilon$ is small compared with $1/C$ and with the distance of $p$ from $\partial\Nc$, these geodesics stay in a compact part of $\Nc$. The difference $z$ of two of them, for $v$ and $v'$, satisfies $|z''|\le C'\epsilon(|z|+|z'|)$, $z(0)=0$ and $z'(0)=v-v'$. So for small $\epsilon$, which does not depend on $\lambda$ and $i$, we have
\begin{equation}\label{eq:exp}
\big|\exp_a(v)-\exp_a(v')-(v-v')\big|\le\tfrac12|v-v'|\qquad(|v|,|v'|\le4\epsilon).
\end{equation}
This is the choice of $\epsilon$. By \eqref{eq:exp} $\exp_a$ is injective on $\{|v|\le4\epsilon\}$, and its image contains $\Vc$: for $x\in\Vc$ we have $|x-a|<2\epsilon$, so $v\mapsto v+x-\exp_a(v)$ is a contraction of $\{|v|\le4\epsilon\}$, and $\exp_a(v)=x$ at its fixed point.

Fix $a$. Since $\Phi_\nu$ is an isometry that is the identity near $a$, it maps $\exp_a(v)$ to $\exp'_a(v)$, with the exponential maps of $g_{\lambda,i_\nu}$ and $g_{\lambda',i'_\nu}$. So on $\Vc$ we have $\Phi_\nu=\exp'_a\circ\exp_a^{-1}$. By \eqref{eq:exp} this map has the Lipschitz constant $3$, and its values lie in a compact part of $\Nc$. By the equation $\partial\partial\Phi_\nu=\Gamma\,\partial\Phi_\nu-\Gamma'(\Phi_\nu)\,\partial\Phi_\nu\partial\Phi_\nu$ its second derivatives are bounded, too. So a subsequence converges in $C^1(\Vc)$ to a map $\Phi:\Vc\to\Nc$. In the limit this equation holds with the Christoffel symbols of $g_\lambda$ and $g_{\lambda'}$, so $\Phi\in C^2$. Hence $\Phi$ is an isometric map from $(\Vc,g_\lambda)$ into $(\Nc,g_{\lambda'})$, and it is the identity for $t<0$. The argument for averaged solutions used only the two lines, and they lie in $\Vc$. It applies to $\Phi$ and gives $f(\lambda)=f(\lambda')$, a contradiction.

\emph{Free passage.} For $\lambda\to0$ $(g_\lambda,J_\lambda)$ tends to $(g_{\lambda=0},J_{\lambda=0})$ in $C^\infty$ on compact subsets of $\Nc$, by the continuity in Theorem~\ref{thm:W}\ref{W:cont}, and they are equal on $M_-$. So a diagonal sequence of exact solutions tends to free passage.
\end{proof}

\begin{remark}\label{rem:streams}
In other words: let a solution consist of finitely many streams of dust whose supports on $\Sigma$ are disjoint bodies, and let it be continued across the first crossing by free passage. If this crossing is regular, free passage is one averaged future among a continuum, and it is a $C^1$ limit of solutions with one velocity. This does not apply to caustics, where the density of a single stream becomes infinite.
\end{remark}

\section{Open sets, examples, absence of symmetry}\label{sec:open}

This section proves Theorem~\ref{thm:A}\ref{A:open} and \ref{A:sym}. It uses Theorem~\ref{thm:W} and standard elliptic theory, but not Theorem~\ref{thm:flex}.

\subsection{Openness}\label{sec:openness}
Let $D_0\in\Uc_N$, with an $N$-stream development $M_*$ and a regular first contact $p$ of the bodies $1$ and $2$. Let $\mathfrak B$ be a small ball around $p$ that meets no other body and in which (C1) and (C2) hold for $ds_i$, $u_i$, $g_*$ at every point. Take $q\in I^+(p)$ close to $p$ and $q'\in I^+(q)$ close to $q$. Then $J^-(q')\cap\Xc$ is contained in the interior of $\mathfrak B$, because these compact sets shrink to $J^-(p)\cap\Xc=\{p\}$. By Theorem~\ref{thm:W}\ref{W:global} every $D$ close to $D_0$ in $\Tc$ has an $N$-stream development $M_D$ that contains a neighbourhood of $J^-(q')\cap J^+(\Sigma)$, as a manifold, such that there the metric is close to $g_*$ in $C^2$, the sets $\overline{W_a}$ of $D$ lie in small neighbourhoods of those of $D_0$, and in these neighbourhoods $u_a$ and $s_a$ are close to those of $D_0$ in $C^1$. So for $D$ close to $D_0$ the bodies of $D$ can meet in $J^-(q)$ only inside $\mathfrak B$, and only the bodies $1$ and $2$. The vector $u_1+u_2$ at $p$ satisfies $(u_1+u_2)(s_i)=\nu_i>0$. So there is a point $z\ll q$ near $p$ with $s_1(z)>0$ and $s_2(z)>0$ for $D_0$, and the same is true for $D$. Hence the set $\Xc_D$ of $D$ meets $J^-(q)$ in $M_D$. Let $p_D$ be a point of the compact set $\Xc_D\cap J^-(q)$ where a time function is smallest. Then $J^-(p_D)\cap\Xc_D=\{p_D\}$ and $p_D\in\mathfrak B$. (C1) and (C2) are strict inequalities for $ds_i$, $u_i$ and $g$, so they hold at $p_D$. So $D\in\Uc_N$, and $\Uc_N$ is open. This is Theorem~\ref{thm:A}\ref{A:open}.

\subsection{Examples}\label{sec:examples}
Let $V_1,\dots,V_N$ be smooth vector fields on $\RR^3$ with $|V_a|<1$, and let $E_a\ge0$ be smooth functions with compact support, $\{E_a>0\}=\{\sigma_a>0\}$ with disjoint closures, $\sigma_a$ smooth, $d\sigma_a\ne0$ on $\{\sigma_a=0\}$. For $\kappa>0$ let $\tilde e=\kappa\sum_aE_a$ and $\tilde\jmath=\kappa\sum_aE_aV_a$. We look for data of the form
\[
h=\varphi^4\delta,\qquad k_{ij}=\varphi^{-2}(LX)_{ij},\qquad(LX)_{ij}=\partial_iX_j+\partial_jX_i-\tfrac23\delta_{ij}\,\partial\cdot X,
\]
where the body $a$ has the energy density $\varphi^{-8}\kappa E_a$ and the momentum density $\varphi^{-10}\kappa E_aV_a$. Then $v_a=\varphi^{-2}V_a$, $|v_a|_h=|V_a|$, and $\rho_a=\varphi^{-8}\kappa E_a(1-|V_a|^2)$ is smooth and positive exactly where $E_a$ is. The constraints are
\begin{equation}\label{eq:constraints}
\partial^j(LX)_{ij}=8\pi\tilde\jmath_i,\qquad\Delta\varphi=-\tfrac18|LX|^2\varphi^{-7}-2\pi\tilde e\,\varphi^{-3}.
\end{equation}
The first equation is linear and elliptic with constant coefficients. It has a unique smooth solution $X=O(1/r)$, $LX=O(r^{-2})$, which is proportional to $\kappa$. For the second one $1$ is a subsolution. Let $\Delta\phi=-\frac18|LX|^2-2\pi\tilde e$ with $\phi=O(1/r)$; then $\phi\ge0$, and $1+\phi$ is a supersolution. So there is a smooth solution with $1\le\varphi\le1+\phi$. The data are $C^\infty$, complete and asymptotically flat. For $\kappa\to0$ we have $h\to\delta$, $k\to0$, $\rho_a\to0$ and $v_a\to V_a$ in $C^k$ on compact sets, for every $k$.

\emph{Contact.} For $\kappa=0$ the solution is Minkowski space with the free motion of bodies without mass. Let $\sigma_1=\frac12(1-|x|^2)$ and $\sigma_2=\frac12(1-|x-3e_1|^2)$, so that $B_1$ and $B_2$ are unit balls, $V_2=-\frac12e_1$, and $V_1=\epsilon\chi_1M$ with a smooth vector field $M$ and a cut-off function $\chi_1$ that is $1$ near $B_1$. For $\epsilon=0$ this is Figure~\ref{fig:bodies}. The bodies touch first at the time $2$ in the single point $x=e_1$. There $u_1(s_2)=\frac12$ and $u_2(s_1)=\frac12(1-\frac14)^{-1/2}=\frac1{\sqrt3}$, and $V$ is spanned by $e_2$ and $e_3$. So (C1) and (C2) hold. By Theorem~\ref{thm:W}\ref{W:global}, applied near the solution with $g=\eta$ and $\rho_a=0$, and by the argument of Section~\ref{sec:openness}, the data with small $\epsilon$ and $\kappa$ are in $\Uc_2$. Further bodies can be added far away. 

The same works for two strictly convex smooth bodies with constant velocities, if the half-line $\RR_+(V_1-V_2)$ enters the interior of $\mathsf Z:=\{x_2-x_1:x_i\in B_i\}$. This set is convex and compact, and $0\notin\mathsf Z$. In flat space the bodies have a common point at the time $\tau$ if and only if $\tau(V_1-V_2)\in\mathsf Z$. Let $\tau'>0$ be the first such time, and $\mathsf m$ an outer normal of $\mathsf Z$ at $\tau'(V_1-V_2)$. Later the half-line meets the interior of $\mathsf Z$, so $\mathsf m\cdot(V_1-V_2)<0$. If $x_i\in B_i$ and $x_2-x_1=\tau'(V_1-V_2)$, then $x_2$ is the point of $B_2$ where $\mathsf m\cdot x$ is largest, and $x_1$ the point of $B_1$ where it is smallest. By strict convexity there is only one such pair. So the bodies touch first in a single point, and there $ds_1=c_1\,\mathsf m\cdot(dx-V_1dt)$ and $ds_2=-c_2\,\mathsf m\cdot(dx-V_2dt)$ with $c_1,c_2>0$. Hence $V=\{dt=0,\ \mathsf m\cdot dx=0\}$ is spacelike, and $\nu_1=u_2(s_1)$ and $\nu_2=u_1(s_2)$ are positive multiples of $-\mathsf m\cdot(V_1-V_2)>0$. So (C1) and (C2) hold, and the data with small $\kappa$ are in $\Uc_2$ as above.

\subsection{Absence of symmetry}\label{sec:symmetry}
For a datum let $\rho=\sum_a\rho_a$, and where $\rho>0$ let $\mathsf B^a{}_b=\nabla_bu^a$ and $\tau_k=\tr(\mathsf B^k)$, $k=1,2,3$. These functions on $\Sigma$ are determined by the datum, because $u^b\nabla_bu=0$ gives the derivative in the direction of $u$. Consider the conditions
\begin{itemize}[leftmargin=2.9em]
\item[(N1)] $\rho$ has its maximum over $\Sigma$ at exactly one point $z$, and the Hessian of $\rho$ at $z$ is non-degenerate;
\item[(N2)] $d\tau_1,d\tau_2,d\tau_3$ are linearly independent on $T_z\Sigma$, and $\tau_1(z)\ne0$.
\end{itemize}

\begin{proposition}\label{prop:nosym}
Let \textup{(N1)} and \textup{(N2)} hold for $D\in\Dc_N$.
\begin{enumerate}
\item\label{sym:data} No isometry of $(\Sigma,h)$ except the identity preserves $k$, $\rho$ and $u$.
\item\label{sym:near} Let $M$ be a connected globally hyperbolic development of $D$ with a $C^{1,1}$ metric that is smooth near $\Sigma$. Then $z$ has a neighbourhood $\Oc\subset M$ such that no isometry of $M$ except the identity maps $z$ into $\Oc$. $M$ has no non-zero Killing field, and no isometry of $M$ except the identity maps $\Sigma$ to itself.
\item\label{sym:futures} Let $D\in\Uc_N$. No two of the maximal futures in Proposition~\textup{\ref{prop:continuum}} are related by an isometry that maps $\Sigma$ to itself, whether it is the identity on $P^-$ or not.
\end{enumerate}
\end{proposition}
Here a development may be any spacetime with Cauchy surface $\Sigma$ that induces the data and satisfies Einstein's equations near $\Sigma$, in particular one of the futures above. A Killing field is a locally Lipschitz vector field whose local flow consists of isometric maps.
\begin{proof}
(i) Such an isometry $\phi$ fixes $z$, and $d\phi_z$ preserves three independent covectors. So $d\phi_z=1$ and $\phi=\id$.

(ii) The differential of $\rho$ vanishes on $T_z\Sigma$, and $u(\rho)=-\rho\tau_1\ne0$ at $z$. So $d\rho,d\tau_1,d\tau_2,d\tau_3$ are independent at $z$, and $(\rho,\tau_1,\tau_2,\tau_3)$ are coordinates in a neighbourhood $\Oc$ of $z$ in $M$ in which $\rho>0$ and $\tau_1\ne0$. Let $\Phi$ be an isometry of $M$ with $\Phi(z)\in\Oc$. Near $z$ it preserves $G=8\pi\rho uu$. So it preserves $\rho$ and maps $u$ to $u$ or to $-u$. In the second case it would map $\tau_1$ to $-\tau_1$, but $\tau_1$ has one sign in $\Oc$. So $\rho$ and all $\tau_k$ have the same values at $z$ and at $\Phi(z)$. Hence $\Phi(z)=z$, $d\Phi_z$ preserves four independent covectors, and $\Phi=\id$ by Lemma~\ref{lem:UI}. This argument needs $\Phi$ only near $z$. So the local flow of a Killing field is the identity near $z$ for small times, and by Lemma~\ref{lem:UI}, applied to neighbourhoods of curves that start at $z$, the field vanishes everywhere. An isometry that maps $\Sigma$ to itself preserves $\rho$ on $\Sigma$, because near $\Sigma$ there is at most one stream at each point. By (N1) it fixes $z\in\Oc$, so it is the identity.

(iii) Let $\Phi:M\to M'$ be such an isometry. Both futures contain $M_0\supset P^-$, which is connected. As in (ii) $\Phi$ preserves $\rho$ on $\Sigma$, fixes $z$, maps $u$ to $u$, since $\tau_1(z)\ne0$, and has $d\Phi_z=1$. By Lemma~\ref{lem:UI} it is equal to the inclusion on $M_0$. So it is the identity on $P^-$, and such isometries do not exist.
\end{proof}

\emph{\textup{(N1)} and \textup{(N2)} are open conditions in $\Tc$,} since they contain at most two derivatives of $\rho$, $u$ and $h$ and one of $k$, and $\rho=0$ outside the bodies. \emph{They hold for some of the examples.} Let $E_1$ have a non-degenerate maximum at $z=0$ that is larger than all other values of $E_1$ and than those of the other $E_a$, and let $M^i(x)=m_ix^i+\frac12(x^i)^2$ with $(m_1,m_2,m_3)=(1,2,3)$. For $\kappa\to0$ the datum tends to flat space with $\rho/\kappa\to E_1(1-\epsilon^2|M|^2)$ near $B_1$. There $\mathsf B^i{}_j=\epsilon\,\partial_jM^i+O(\epsilon^2)$, and all components of $\mathsf B$ with an index $0$ are $O(\epsilon^2)$, in $C^1$. So $\epsilon^{-k}\tau_k=\sum_i(m_i+x^i)^k+O(\epsilon)$ with the differential $k\sum_im_i^{k-1}dx^i+O(\epsilon)$ at $0$. For $k=1,2,3$ the leading terms are linearly independent (Vandermonde), and $\tau_1(0)=6\epsilon+O(\epsilon^2)$. So for small $\epsilon$ and for $\kappa$ small depending on $\epsilon$ (N1) and (N2) hold, with a maximum close to $0$. Hence $\Uc_N'=\{D\in\Uc_N:\text{(N1), (N2) hold}\}$ is open and not empty for $\Sigma=\RR^3$, and it contains complete, asymptotically flat data. With Proposition~\ref{prop:nosym} this proves Theorem~\ref{thm:A}\ref{A:sym}. \qed

\medskip
Not excluded is an isometry of a development that moves $\Sigma$ to another surface and $z$ far away. It is not claimed that $\Uc_N$ is dense in $\Dc_N$: bodies may miss each other.

\subsection{Matter in the gap, and what the topology sees}
\begin{remark}[matter in the gap]\label{rem:gap}
\emph{Every datum of Section~\textup{\ref{sec:examples}} is a limit, in $C^k$ on compact sets for every $k$, of complete, asymptotically flat $C^\infty$ data with dust of one smooth velocity for which $\{\rho>0\}$ is a ball that contains all the bodies.} So the class of data with separate bodies contains no neighbourhood of such a datum in the set of all smooth data with dust.

\emph{Proof.} Let $\mathsf G$ be an open ball that contains the bodies, $E'$ smooth with $\{E'>0\}=\mathsf G$, and $V$ a smooth convex combination of the $V_a$ with $V=V_a$ near $B_a$, so that $|V|<1$. For $\kappa'>0$ replace $\tilde e$ by $\tilde e+\kappa'E'$ and $\tilde\jmath$ by $(\tilde e+\kappa'E')V$ in \eqref{eq:constraints}. Then $X$ is an affine function of $\kappa'$. The right side of the second equation is nondecreasing in $\varphi$. So the difference $w$ of the solutions for $\kappa'$ and for $0$ satisfies $\Delta w-\mathsf c\,w=\mathsf f$ with $\mathsf c\ge0$ and $|\mathsf f|\le C\kappa'(1+|x|)^{-4}$. By the maximum principle $|w|\le C'\kappa'$, and the derivatives converge by elliptic regularity. \qed

One expects that in such data the thin dust is compressed before the bodies meet. What happens then is not studied here.
\end{remark}

\begin{remark}[what the topology sees]\label{rem:topology}
The physical part $\pi(D)$ of a datum $D$ consists of $h$, $k$, the bodies $B_a$, the densities $\rho_a$ and the velocities $v_a$ on $B_a$. \emph{$\Uc_N$ and $\Uc_N'$ are unions of fibres of $\pi$.} So it does not matter how $v_a$ is continued outside $B_a$ and which function $s_a$ is used: if one representative of a physical datum is close to a representative of an element of $\pi(\Uc_N)$, it belongs to $\Uc_N$ with all its representatives. \emph{Proof.} An $N$-stream development of $D$ is one for all data with the same physical part. For the geodesics that start in $B_a$ are the same, with all derivatives, so near them the second velocity field is smooth, too, and nothing else is asked of it. Two functions $s_a$ for the same body differ near $\partial B_a$ by a smooth positive factor. So $ds_i$, $\nu_i$ change at a first contact by positive factors, and (C1), (C2) do not change. (N1) and (N2) contain only $h$, $k$, $\rho$ and $u$ near $z$. \qed
\end{remark}

\section{Several dusts that exchange matter}\label{sec:dusts}

For one dust local existence without symmetry is known \cite{ChoquetBruhatFriedrich2006}. The difficulty is that the metric should have two derivatives more than the density, while the wave equation gives only one. For one dust one can differentiate the equation for $g$ along $u$. For several dusts we split the metric into one part for each dust, and use for each part the energy current in the direction of its own dust.

\subsection{Setting and statement}
Let $\TT$ be a flat torus of dimension $3$, $(t,x)\in[0,\delta]\times\TT$, and $\hat g$ a smooth background metric. The unknowns are $g$ and $(\vv_a,\mu_a)$, $a\le m_0$. With $\Hg^c=g^{ab}(\Gamma^c_{ab}-\hat\Gamma^c_{ab})$ consider
\begin{equation}\label{eq:W}
\begin{aligned}
g^{cd}\partial_c\partial_dg_{ab}&=\Qg_{ab}(t,x,g,\partial g)-16\pi\textstyle\sum_a\mu_a\big(\vv_a\vv_a+\frac12g\big)_{ab},\\
\vv_a^c\partial_c\vv_a^b&=-\Gamma^b_{cd}\vv_a^c\vv_a^d,\qquad\partial_c\big(\sg\,\mu_a\vv_a^c\big)=\sg\,\sigma_a(t,x,\mu,\vv;\lambda).
\end{aligned}
\end{equation}
Here $\sigma_a$ is smooth, $\lambda$ lies in a compact set of parameters, and the smooth function $\Qg$ is such that the first line is $\Ric-\nabla_{(a}\Hg_{b)}=8\pi(T-\frac12g\,\tr T)$ for $T=\sum_a\mu_a\vv_a\vv_a$.

\begin{theorem}\label{thm:W}
Let the data at $t=0$ be $C^\infty$, $g$ close to a constant Lorentz metric for which $t$ is a time function, and $\vv_a$ unit, future directed and close to constants.
\begin{enumerate}
\item\label{W:local} There are $\delta>0$ and a unique $C^\infty$ solution of \eqref{eq:W} on $[0,\delta]\times\TT$. $\delta$ depends only on bounds for $(g,\partial_tg)$ in $H^5\times H^4$, $\vv_a$ in $H^4$ and $\mu_a$ in $H^3$.
\item\label{W:cont} The solution depends continuously in $C^\infty$ on the data and on $\lambda$. If data stay bounded in $H^{s+2}\times H^{s+1}$, $H^{s+1}$, $H^s$ with an integer $s\ge3$ and converge in $L^2$, the solutions converge in the same spaces with $s$ replaced by any $s'<s$.
\item\label{W:speed} Two $C^\infty$ solutions, defined near a point $x_0$ of $\{t=0\}$ for $t\ge0$, with the same data near $x_0$ are equal near $x_0$. So on a manifold solutions with the same data on a spacelike hypersurface agree on the common domain of dependence.
\item\label{W:gauge} If $\sum_a\sigma_a\vv_a=0$ for the solution, and the data satisfy the constraints and $\Hg=0$, then $\Hg=0$ and Einstein's equations hold on the domain of dependence.
\item\label{W:global} Every $D\in\Dc_N$ has an $N$-stream development. Let $M_*$ be one for $D_0$, with $O_a$ as in Section~\textup{\ref{sec:data}}, and $\Kc=J^-(q')\cap J^+(\Sigma)\subset M_*$ with $q'\in I^+(\Sigma)$; here $\rho_a=0$ is allowed for $D_0$, and then $\overline{W_a}$ denotes the union of the geodesics that start in $B_a$. Let $O'_a\subset O_a$ be neighbourhoods of $\overline{W_a}\cap\Kc$, and $\epsilon>0$. There are neighbourhoods $\Kc'$ of $\Kc$ and $O''_a\subset O'_a$ of $\overline{W_a}\cap\Kc$ such that every $D\in\Dc_N$ that is close enough to $D_0$ in $\Tc$ has an $N$-stream development that contains $\Kc'$, as a manifold, with these properties: $g$ is $\epsilon$-close to $g_*$ in $C^2$ on $\Kc'$; the sets $\overline{W_a}\cap\Kc'$ of $D$ lie in $O''_a$; on $O''_a$ the fields $\vv_a$ and $s_a$ of $D$ are defined and $\epsilon$-close in $C^1$ to those of $D_0$.
\end{enumerate}
\end{theorem}

Nothing is said in (v) about $\vv_a$ away from the bodies, where its geodesics may focus.

\subsection{The estimate}\label{sec:estimate}
Let $y_a^i=\vv_a^i/\vv_a^0$, $Y_a=\partial_t+y_a^i\partial_i$ and $\varrho_a=\sg\,\vv_a^0\mu_a$. Then $\partial_t\varrho_a+\partial_i(y_a^i\varrho_a)=\sg\,\sigma_a$, and $-16\pi\mu_a(\vv_a\vv_a+\frac12g)=\varrho_a\Lambda_a$ with a smooth function $\Lambda_a$ of $(g,\vv_a)$. Write $g=h^{(0)}+\sum_{a\ge1}h^{(a)}$ with
\[
g^{cd}\partial_c\partial_dh^{(0)}=\Qg(t,x,g,\partial g),\qquad g^{cd}\partial_c\partial_dh^{(a)}=\varrho_a\Lambda_a,\qquad h^{(a)}=\partial_th^{(a)}=0\ \text{ at }t=0\quad(a\ge1).
\]
Let $s\ge3$ be an integer and
\[
\Nn_s=\sum_{a\ge0}\big(\|h^{(a)}\|_{H^{s+2}}+\|\partial_th^{(a)}\|_{H^{s+1}}\big)+\sum_{a\ge1}\big(\|\vv_a\|_{H^{s+1}}+\|\varrho_a\|_{H^s}\big).
\]
Suppose that $\Nn_s\le R$ on $[0,\delta]$. We estimate $\Nn_s(t)$ by the data and $C(R)t$.

\emph{Velocities and densities.} The right side of the equation for $\vv_a$ is bounded in $H^{s+1}$, as $\Gamma$ is. For $|\beta|\le s$
\begin{equation}\label{eq:rhoeq}
\partial_t\partial^\beta\varrho+\partial_k(y^k\partial^\beta\varrho)=\partial^\beta(\sg\,\sigma)-\partial_k\big([\partial^\beta,y^k]\varrho\big),
\end{equation}
and the last term contains at most $s+1$ derivatives of $y$ and $s$ of $\varrho$. So both norms at the time $t$ are at most their initial values plus $C(R)t$. The same holds for $h^{(0)}$ by the usual energy estimate, since $\Qg(t,x,g,\partial g)$ is bounded in $H^{s+1}$.

\emph{The parts $h=h^{(a)}$, $a\ge1$.} We omit the index $a$. Let $\psi=\partial^\alpha h$ with a spatial multi-index $|\alpha|\le s+1$. Then
\[
g^{cd}\partial_c\partial_d\psi=\Lambda\,\partial^\alpha\varrho+F_\alpha,\qquad\|F_\alpha\|_{L^2}\le C(R),
\]
because $[\partial^\alpha,\Lambda]\varrho$ contains at most $s$ derivatives of $\varrho$ and $s+1$ of $\Lambda$, and $[\partial^\alpha,g^{cd}]\partial_c\partial_dh$ at most $s+1$ of $g$ and $s$ of $\partial^2h$, where $\partial_t^2h$ is taken from the equation. For $|\alpha|=s+1$ the term $\Lambda\,\partial^\alpha\varrho$ is not in $L^2$. Multiply the equation by $Y\psi$. Since $Y$ and $dt$ are timelike, there is an energy $\Ec(t)\ge c_0\|\partial\psi\|^2_{L^2}$ with
\[
\Big|\Ec(t)-\Ec(0)+\int_0^t\!\!\int\big(\Lambda\,\partial^\alpha\varrho+F_\alpha\big)\,Y\psi\,dx\,dt'\Big|\le C(R)\int_0^t\Ec .
\]
We integrate by parts along $Y$ and use \eqref{eq:rhoeq} with $\beta=\alpha$:
\begin{equation}\label{eq:parts}
\begin{aligned}
\int_0^t\!\!\int\Lambda\,\partial^\alpha\varrho\;Y\psi={}&\Big[\int\Lambda\,\partial^\alpha\varrho\;\psi\Big]_0^t\\
&-\int_0^t\!\!\int\psi\Big\{(Y\Lambda)\,\partial^\alpha\varrho+\Lambda\,\partial^\alpha(\sg\,\sigma)-\Lambda\,\partial_k\big([\partial^\alpha,y^k]\varrho\big)\Big\}.
\end{aligned}
\end{equation}
In each term one spatial derivative can be moved to $\psi$ and to the coefficient. What remains contains at most $s$ derivatives of $\varrho$ and $s+1$ of $y$; in particular $\|[\partial^\alpha,y^k]\varrho\|_{L^2}\le C(\|\partial y\|_{L^\infty}\|\varrho\|_{H^s}+\|y\|_{H^{s+1}}\|\varrho\|_{L^\infty})$. The coefficient $Y\Lambda$ is bounded in $W^{1,\infty}$, since $\partial\vv$ and $\partial g$ are bounded in $H^s$ and $s-1>\frac32$. So the integral over time is at most $C(R)t$. The boundary term vanishes at $t=0$, and at the time $t$ it is at most $C_0\|\varrho(t)\|_{H^s}(\|\partial\psi\|_{L^2}+C(R)\|\psi\|_{L^2})$, where $C_0$ depends only on $\sup|\Lambda|$. Moreover $\psi=0$ at $t=0$, so $\|\psi(t)\|_{L^2}\le\int_0^t\|\partial_t\psi\|_{L^2}$. Together
\[
\Ec(t)\le C_0'\,\|\varrho(0)\|_{H^s}^2+C(R)\,t .
\]
So if $R$ is large compared with the data and $t\le\delta(R)$, the bound $\Nn_s\le R$ is reproduced.

\subsection{Proof of Theorem~\ref{thm:W}\ref{W:local} and~\ref{W:cont}}
\emph{Iteration.} Given $(h,\vv,\varrho)^{(\nu)}$ with $\Nn_s\le R$, solve the linear equations
\begin{gather*}
Y^{(\nu)}\vv^{(\nu+1)}=-\big(\Gamma\vv\vv/\vv^0\big)^{(\nu)},\qquad\partial_t\varrho^{(\nu+1)}+\partial_i\big(y^{i(\nu)}\varrho^{(\nu+1)}\big)=(\sg\,\sigma)^{(\nu)},\\
g^{cd(\nu)}\partial_c\partial_dh^{(a)(\nu+1)}=\varrho_a^{(\nu+1)}\Lambda_a^{(\nu)},\qquad g^{cd(\nu)}\partial_c\partial_dh^{(0)(\nu+1)}=\Qg^{(\nu)}
\end{gather*}
with the given data. In \eqref{eq:parts} only the transport of $\varrho^{(\nu+1)}$ along $Y^{(\nu)}$ and bounds for $Y^{(\nu)}\Lambda^{(\nu)}$ are used, and $\partial_t\vv^{(\nu)}$ is bounded in $H^s$ by its equation. So the estimate holds for each step.

\emph{Contraction.} Let $\mathfrak d^{(\nu)}$ be the norm of the difference of two successive iterates at the level $s=0$: $h\in H^2$, $\partial_th\in H^1$, $\vv\in H^1$, $\varrho\in L^2$. The differences satisfy equations of the same form with the additional sources $(\delta y)\partial\vv$ and $\delta(\Gamma\vv\vv/\vv^0)$ in $H^1$, $\partial_i(\delta y^i\varrho)$ and $\delta(\sg\,\sigma)$ in $L^2$, $\varrho\,\delta\Lambda$ and $\delta g^{cd}\partial_c\partial_dh$ in $H^1$. They are bounded by $C(R)$ times the differences, since $\partial\vv$, $\partial^2h$ and $\varrho$ are bounded in $W^{1,\infty}$ for $s\ge3$. For $|\alpha|=1$ \eqref{eq:parts} is used for $\delta\varrho$. The source $\partial_i(\delta y^i\varrho)$ of its transport gives $\int\partial_j(\psi\Lambda)\,\partial_i(\delta y^i\varrho)$, which is bounded in the same way. All differences vanish at $t=0$. So $\sup\mathfrak d^{(\nu+1)}\le C(R)\,\delta^{1/2}\sup(\mathfrak d^{(\nu)}+\mathfrak d^{(\nu-1)})$, and for small $\delta$ the iteration converges, by interpolation in all norms with $s'<s$. The same estimate for two solutions with different data or parameters gives uniqueness on $\TT$ and \ref{W:cont} for a fixed $s$.

\emph{Smoothness.} For integers $s'>3$ the estimates hold in the form
\[
\Nn_{s'}(t)^2\le C_{s'}\Big(1+\Nn_{s'}(0)^2+\int_0^t\Nn_{s'}^2\Big)
\]
with constants that depend on $\Nn_3$ and, by induction, on $\Nn_{s'-1}$, because in every product at most one factor carries the highest number of derivatives (Moser's inequalities). For the iterates this gives bounds that are uniform in $\nu$, with the previous iterate under the integral. So $\Nn_{s'}$ stays finite on the interval $[0,\delta]$ that belongs to $s=3$. Derivatives with respect to $t$ follow from the equations. This proves \ref{W:local} and \ref{W:cont}. \qed

\subsection{Proof of Theorem~\ref{thm:W}\ref{W:speed} and~\ref{W:gauge}}
\ref{W:speed} In each linear step of the iteration signals have finite speed: for small $\delta$ the lines of $Y^{(\nu)}$ and the cones of $g^{(\nu)}$ lie in one fixed cone. So if two sets of data, and two systems \eqref{eq:W} with additional smooth forcing terms, agree in a ball, the constructed solutions agree in the cone over it. Let now an arbitrary $C^\infty$ solution be given near $x_0$. Extend its fields smoothly to $[0,\delta]\times\TT$, as functions. They solve \eqref{eq:W} with smooth forcing terms that vanish near $x_0$. By uniqueness on $\TT$ the iteration for this system gives these fields. So near $x_0$ they are equal to the solution that is constructed from the data. The global statement follows in the usual way: the set of points $x$ for which the two solutions agree on the part of $J^-(x)$ after the hypersurface is open and closed.

\ref{W:gauge} $\vv_a$ remains a unit vector by the geodesic equation. By \eqref{eq:W} $\nabla_cT^{cb}=\sum_a\sigma_a\vv_a^b=0$. So the Bianchi identity gives a linear homogeneous wave equation for $\Hg$, and its data vanish because of the constraints. \qed

\subsection{Proof of Theorem~\ref{thm:W}\ref{W:global}}
\emph{Existence.} Near each point of $\Sigma=\{0\}\times\Sigma\subset\RR\times\Sigma$ solve \eqref{eq:W} with $\sigma_a=0$, a smooth background $\hat g$ on $\RR\times\Sigma$, $g_{00}=-1$ and $g_{0i}=0$ on $\Sigma$, and $\partial_tg_{0c}$ chosen such that $\Hg=0$; cut the data off outside a small ball and use \ref{W:speed}. The local solutions agree where they overlap, since the gauge is the same. Their union contains a globally hyperbolic neighbourhood of $\Sigma$, in which we keep only the part of each velocity field near its body.

\emph{Stability: choices for $D_0$.} Take $\hat g=g_*$ as background. Let $\tau$ be a smooth function on $M_*$ with timelike gradient and $\Sigma=\{\tau=0\}$ whose levels are Cauchy surfaces \cite{BernalSanchez2006}. We describe the points of $M_*$ by $(\tau,x)$, where $x\in\Sigma$ is the point in which the line of the gradient of $\tau$ through the given point meets $\Sigma$. These lines are timelike and orthogonal to the levels of $\tau$, so in these coordinates $g_{*00}<0$ and $g_{*0i}=0$. Let $q''\in I^+(q')$ and $\Kc_0=J^-(q'')\cap J^+(\Sigma)$, with $q''$ so close to $q'$ that $\overline{W_a}\cap\Kc_0\subset O'_a$. All slices $\{\tau=\text{const}\}$ below are taken inside $\Kc_0$, and so are neighbourhoods in them. A causal curve to the past from a point of $\Kc_0$ stays in $\Kc_0$ until it meets $\Sigma$.

\step{Velocities without focusing.} Let $\mathsf c$ be a smooth future unit field on $M_*$, and let $\chi_a\in C^\infty(M_*,[0,1])$ have its support in $O_a$ and be $1$ on a neighbourhood $\mathsf P_a$ of $\overline{W_a}\cap\Kc_0$. Let $\hat u_a$ be $\chi_au_a+(1-\chi_a)\mathsf c$, normalised. This field is smooth and equal to $u_a$ on $\mathsf P_a$. Take coordinate balls of one small radius in the slices, around all points of $\Kc_0$, so small that $g_*$ and $\hat u_a$ are close to constants in them; they may reach out of $\Kc_0$. In these balls, after cutting off, $(g_*,\partial g_*,\hat u_a,\rho_a)$ is bounded in the norms of \ref{W:cont} with $s=4$ by one constant $R_1$. Let $\delta$ be a time that \ref{W:local} gives for the bound $R_1+1$ in the norms with $s=3$, not larger than the height of the cones over the balls of half the radius. Choose $0=\tau_0<\dots<\tau_J$ with steps shorter than $\delta$ such that $\tau\le\tau_J$ on $\Kc_0$. From now on $J$ is fixed.

On the step from $\tau_j$ to $\tau_{j+1}$ let $\hat u_a^{(j)}$ be the geodesic field of $g_*$ that is equal to $\hat u_a$ on $\{\tau=\tau_j\}$. \emph{It is smooth on the whole step in $\Kc_0$, and $(g_*,\hat u_a^{(j)},\rho_a)$ solves \eqref{eq:W} there.} For as long as $\hat u_a^{(j)}$ is smooth, $\rho_a\hat u_a^{(j)}=\rho_au_a$: lines that start where $\rho_a>0$ start in $\mathsf P_a$ and are lines of $u_a$, and on the other lines $\rho_a=0$. So these fields solve \eqref{eq:W}, and by \ref{W:speed} they are in $\Kc_0$ equal to the solution of \ref{W:local}, which is smooth on the whole step.

\step{Nested domains.} The solution for $D$ will be known on a domain that becomes smaller with each step, and the balls above need not lie in it. Therefore choose now, after $J$, points $q''=q_0\gg q_1\gg\dots\gg q_J\gg q'$ and, for $j<J$, cut-off functions $\xi_j$ in $\{\tau=\tau_j\}$ with $\xi_j=1$ near $J^-(q_{j+1})$ and support in $I^-(q_j)$, where the pasts refer to $g_*$. If at $\tau_j$ the data of $D$ are known in $J^-(q_j)$, we start the next step with
\[
\xi_j\cdot(\text{data of }D)+(1-\xi_j)\cdot(g_*,\partial g_*,\hat u_a,\rho_a),
\]
velocities normalised. As $\xi_j$ does not depend on $D$, these data are as close to those of $D_0$ as the data of $D$ are, up to a constant factor. For $D$ close to $D_0$ the metric of the step is close to $g_*$, and its causal curves to the past from points of $J^-(q_{j+1})$ meet $\{\tau=\tau_j\}$ where $\xi_j=1$. So in $J^-(q_{j+1})$ the solution is the one for $D$ by \ref{W:speed}, and $\Hg=0$ there by \ref{W:gauge}.

\step{Nested neighbourhoods.} Omit the index $a$. Choose for $j=0,\dots,J$ compact neighbourhoods $\mathsf N_j^-\subset\intr\mathsf N_j\subset\mathsf N_j\subset\mathsf P$ of $\overline W\cap\{\tau=\tau_j\}$ in the slice such that $\mathsf N_{j+1}$ lies in the interior of the image of $\mathsf N_j^-$ under the flow of $\hat u^{(j)}$. This is possible, because $\overline W\cap\{\tau=\tau_{j+1}\}$ is contained in the image of $\overline W\cap\{\tau=\tau_j\}$ under this flow, which is a diffeomorphism onto its image. If these sets are small, the lines from $\mathsf N^-_j$ stay in $O'$ during the step. The union of these tubes over all $j$, continued a little to the past of $\Sigma$ along $u$, is a neighbourhood of $\overline W\cap\Kc$. Let $O''$ be an open set that contains $\overline W\cap\Kc$ and whose closure lies in the interior of these tubes.

\step{One step for $D$.} \emph{Claim: let $0\le j\le J$. If $D$ is close to $D_0$, it has a solution in $J^-(q_j)\cap\{0\le\tau\le\tau_j\}$ such that on $J^-(q_j)\cap\{\tau=\tau_j\}$
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $(g,\partial g)$ and $\rho_a$, and $\vv_a$ on $\mathsf N_j$, are bounded in the norms of \textup{\ref{W:cont}} with $s=4$ and close to those of $D_0$ in the norms with any $s'<4$;
\item $s_a$ is defined on $\mathsf N_j$ and $C^2$-close to that of $D_0$, and $\{\rho_a>0\}=\{s_a>0\}\cap\mathsf N_j\subset\mathsf N_j^-$.
\end{enumerate}}
For $j=0$ this is closeness in $\Tc$, with a compact set $K$ that is a neighbourhood of $\Kc_0\cap\Sigma$ and of the bodies. For $D_0$ the function $s_a$ is less than a negative constant on $(\Kc_0\cap\Sigma)\setminus\mathsf N_0^-$, so this set contains no point of the body $a$ of $D$. The components $g_{0c}$ on $\Sigma$ are taken from $g_*$, and $\partial_tg_{0c}$ from $\Hg=0$. Since $g_{*00}<0$ and $g_{*0i}=0$, this gives a Lorentzian metric for every Riemannian metric $h$ on $\Sigma$.

Let the claim hold for $j$. Let $\zeta$ be a cut-off function in the slice, $\zeta=1$ near $\mathsf N_j^-$, with support in $\intr\mathsf N_j$. Replace $\vv_a$ by $\hat u_a+\zeta(\vv_a-\hat u_a)$, normalised with the metric of $D$. As $\hat u_a=u_a$ on $\mathsf N_j$, the new velocity is close to $\hat u_a$ on the whole slice. As $\rho_a=0$ where $\zeta\ne1$, $\rho_a\vv_a$ has not changed. Continue the data with $\xi_j$ as above. If $D$ is close enough to $D_0$, they are bounded by $R_1+1$ in the norms with $s=3$. So \ref{W:local} gives a solution on the step, in the balls, and solutions in different balls agree where they overlap by \ref{W:speed}. By \ref{W:cont} the solution is close to $(g_*,\hat u_a^{(j)},\rho_a)$, $g$ in $C^3$ and $\vv_a$ in $C^2$, and it stays bounded for $s=4$ by the last part of the proof of \ref{W:local}. The function $s_a$ is transported from $\mathsf N_j$. The lines of $D$ that end in $\mathsf N_{j+1}$ start in $\mathsf N_j^-$, so $s_a$ is defined on $\mathsf N_{j+1}$ and $C^2$-close. No line with $\rho_a>0$ starts outside $\mathsf N_j^-$, and for $D_0$ $s_a$ is less than a negative constant on the image of $\mathsf N_j^-$ outside $\mathsf N_{j+1}^-$. So $\{\rho_a>0\}$ for $D$ at $\tau_{j+1}$ is contained in $\mathsf N_{j+1}^-$. This is the claim for $j+1$.

After $J$ steps, that is, after finitely many conditions on $D$, we have a solution in $J^-(q_J)\cap J^+(\Sigma)$. This is a neighbourhood of $\Kc$ in $J^+(\Sigma)$, and the solution has the properties in \ref{W:global}. At the slices $\tau_j$ it is $C^\infty$, because $\rho_a\vv_a$ is not changed there, so that all derivatives of $g$ fit.

\step{The development} of $D$ is the union of $I^-(\hat q)\cap J^+(\Sigma)$ for the new metric, with $\hat q$ slightly after $q'$, and a thin development of $\Sigma$. The latter is constructed as under \emph{Existence}, now with the background $g_*$ and with $g_{0c}=g_{*0c}$ on $\Sigma$. These data are Lorentzian also far from $\Kc$, where the metric of $D$ need not be close to that of $D_0$, and near $\Kc\cap\Sigma$ they are the data of the first part. By \ref{W:local}, used in both directions of time, the latter contains near $\Kc\cap\Sigma$ a neighbourhood that is the same for all $D$ close to $D_0$, with the same closeness. The two parts agree on the overlap. The union is globally hyperbolic with Cauchy surface $\Sigma$: a causal curve followed to the past from a point of the first part stays in it until it meets $\Sigma$, and one that starts in the second part meets $\Sigma$ there or enters the first part. \qed

\subsection{Use in Section~\ref{sec:average}}\label{sec:use}
The choices are made in the following order. \emph{First} take a small number $r_1>0$. We change the fields at $t=0$, that is, $g_*$ and $\partial_tg_*$, $\rho_i$, $u_i$, $s_i$ and the prescribed $w_j$, only where $|y|\ge r_1$, and the background $\hat g=g_*$ only there and for times outside an interval around $0$, and obtain smooth fields on a torus with $g$ and all velocities close to constants. For small $r_1$ this is possible. The functions $c_j$ are continued in any smooth way to velocities that are not close to those at $p$. Where $|y|<r_1$, the data satisfy the constraints and $\Hg=0$. Nothing so far depends on $\delta$ or on $\lambda$. So \ref{W:local} gives one time $t_1>0$ such that \eqref{eq:W} has a $C^\infty$ solution on $[0,t_1]\times\TT$ for every $\lambda\in[0,1]$, and by \ref{W:cont} it depends continuously on $\lambda$ in $C^\infty$. Transport $s_i$ with the velocity $u_i$ of this solution. Then all fields and each of their derivatives are uniformly continuous in $(\lambda,t,x)\in[0,1]\times[0,t_1]\times\TT$.

\emph{Only now} choose $\delta_1<t_1$ with $4C_0\delta_1<r_1$ so small that for $\delta=\delta_1$ and for all $\lambda\in[0,1]$ the metric is $\eps_0$-close to $g_*(p)$ on $\Nc\cap\{t\ge0\}$ and the velocities are there as close to their values at $p$ as \eqref{eq:mean} requires. The same is then true for every $\delta\le\delta_1$, because $\Nc$ becomes smaller with $\delta$. By the choice of $C_0$ a causal curve that is followed to the past from a point of $\Nc\cap\{t\ge0\}$ stays in $\Nc$ until it reaches $\{t=0,\ |y|<4C_0\delta\}$. By \eqref{eq:mean} $\sum_a\sigma_a\vv_a=0$ on $\Nc\cap\{t\ge0\}$. So by \ref{W:gauge} $\Hg=0$ and Einstein's equations hold there. This is the solution that is used in Section~\ref{sec:average}.

\section{Questions}\label{sec:questions}

The following is not answered in this paper.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Does every maximal future contain the smooth part $M_0$, and is none of them of class $C^2$?} We construct a continuum of maximal futures that contain $M_0$. That a weak solution cannot leave the smooth one before the contact would be a uniqueness theorem for $C^{1,1}$ metrics, with an estimate for the difference of a smooth and a rough solution. For fluids with pressure such a theorem is proved in \cite[Theorem~I]{Companion}; dust is not covered there. Theorem~\ref{thm:A}\ref{A:ends} says that no metric near $p$ with a continuous energy tensor continues the smooth solution; it does not by itself exclude a maximal future that is smooth and different. It also leaves open whether there is a distinguished future with a piecewise continuous energy tensor.
\item \emph{Thin matter in the gap.} What happens to data as in Remark~\ref{rem:gap}? One expects that the thin dust is compressed, and its velocity gradient may become infinite before the bodies meet. A theorem about such data would be needed for an open set among all smooth data.
\item \emph{Matter with pressure.} Is there a similar result for two bodies of gas? After the contact of two bodies of gas one expects two shocks and no free passage. Non-uniqueness after shocks is proved in \cite{Paper2} for a radiation fluid, in spherical symmetry, and in \cite{Companion} for ordinary gases and for a dense set of data without symmetry. We claim nothing for bodies of gas.
\item \emph{Densities that jump at the surface}, as for homogeneous balls. The estimates in Proposition~\ref{prop:average} hold in the same way. What is missing is Theorem~\ref{thm:W} for densities that are only piecewise smooth.
\item \emph{Other contacts.} Nothing is claimed if the surfaces touch tangentially in spacetime, as for bodies that graze each other, so that (C2) fails, or if three bodies touch in one point.
\item \emph{How different do the futures become?} In Theorem~\ref{thm:B} the averaged futures differ in the amount of matter that is scattered, and near the contact this amount is small (Remark~\ref{rem:select}). In \cite{Paper3} differences on the largest scale are constructed for special spherically symmetric data. Is something of this kind possible for an open set of data?
\item \emph{Which future is the right one?} The equations contain no rule for what is not resolved. Additional principles, for instance a limit of matter with small pressure and viscosity, or the Einstein--Vlasov system, may select a future. We do not know which of the futures constructed here, if any, is such a limit.
\end{enumerate}

\section{Verification and use of AI}\label{sec:ai}

The results and proofs in this paper were developed with an AI system (Claude, by Anthropic) that was directed by the author. The author chose the questions and organised the work and the checks; the mathematical arguments, the computations and the drafts of the text were produced by the AI system.
\responsibility{The author takes responsibility for the content. At the date of this text no human expert has checked the proofs.}

\emph{Who has read what.} An earlier and longer text with the same construction was read by two sessions of the AI system that had not written it. Between them they derived most of its proofs again. The first one found that the stability statement, Theorem~\ref{thm:W}\ref{W:global}, was false as worded, because the velocity of a body was followed also where there is no matter and where its geodesics may focus. The second one read the repaired text and found that in the proof of this statement the order of the choices was circular; the paragraph on nested domains in Section~\ref{sec:dusts} is its repair. The other points they raised were gaps and wordings that were repaired; neither of them found a false step in the remaining proofs. The proofs in Sections~\ref{sec:setting}, \ref{sec:ends} and~\ref{sec:futures} that had been taken from further texts were read there by sessions that had not written them. The present text was written from these texts by one more session, which went through the proofs again and added some short passages. The first version of it was read by a further session that had written neither text. This session derived the main steps again and compared Theorem~\ref{thm:flex} and its hypotheses with \cite{Paper1}. It found no false theorem, lemma or proposition. It found that the order of the choices in Section~\ref{sec:use} was circular as worded, that one sentence in the introduction was wrong and that several sentences said more than was proved, and that some short arguments were missing. One last session repaired this. It noticed in addition that the comparison with other work had not mentioned \cite{Companion}, and that the first item in the list of new results in Section~\ref{sec:earlier} was therefore too wide; both are corrected.

\emph{Passages with only one reader.} The following was written in this repair. Afterwards it was read by only one more session, which went through the arguments and found no error: Section~\ref{sec:use}, with the sentences in Section~\ref{sec:average} that refer to it and the statement that $K_0$ does not depend on $\lambda$; Remark~\ref{rem:select}; the last paragraph of Section~\ref{sec:ends}; in the proof of Theorem~\ref{thm:B} the choice of the ball $\Vc$, the sentence on the accumulation point and the part on exact solutions; the proof for two strictly convex bodies in Section~\ref{sec:examples}; in the proof of Theorem~\ref{thm:W}\ref{W:global} the coordinates with $g_{*0i}=0$ and what is said about the components $g_{0c}$; and the sentences in Sections~\ref{sec:intro}, \ref{sec:questions} and~\ref{sec:ai} that were changed or added, among them those on \cite{ChenVasseurYu2021}, \cite{FazziniMehmood2025} and \cite{Companion}. The text as a whole has not been read again after the repair. All readers were sessions of the same AI system, so they are not independent like human referees, and their errors may be correlated.

\emph{What the theorems depend on.} Theorem~\ref{thm:A}\ref{A:futures}, except for \ref{A:ends}, and Theorem~\ref{thm:B} depend on Theorem~\ref{thm:flex}. It is taken from \cite{Paper1}, a preprint that has not been refereed by human experts, and its proof was not examined again for this paper. Theorem~\ref{thm:A}\ref{A:open} and~\ref{A:sym}, Proposition~\ref{prop:ends} and Theorem~\ref{thm:W} do not depend on it. Besides \cite{Paper1} the paper uses published theorems on causality for $C^{1,1}$ metrics, on time functions and on elliptic and hyperbolic equations, and no other unpublished text.

\emph{Formal proof of a part.} No statement of the present paper has been checked in a proof assistant. Theorem~\ref{thm:flex} as it stands, with a density that is exactly equal to $n$, has not been checked either. For dust, a version of it has been proved formally in Lean~4 with the library Mathlib (\texttt{theoremA\_bounded} and \texttt{boundary\_step} in \cite{Package}). In this version the density of the exact solution is not equal to $n$ but close to it, within any prescribed positive continuous function, and the bounds at the boundary are included. With this version the proofs in this paper remain valid, except that the density in $\Omega$ is then continuous and as close as we like to the smooth function $n$, instead of equal to it. There is no formal proof that this version is sufficient here.

\emph{Role of the computer.} No step of the proofs needs a computer. Lemma~\ref{lem:hull} was tested as a linear programme for $150$ random pairs of streams, and the numbers in Sections~\ref{sec:examples} and~\ref{sec:symmetry} were computed again by a program. Figure~\ref{fig:bodies} shows the free motion of two balls in flat space and was drawn by a small script.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}